\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={Cycle Correlations in the Critical Window of Luce and Mallows Permutations},pdfauthor={Adam Guetz}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{stoppedlemma}{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{observation}[theorem]{Observation}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\PD}{\mathrm{PD}(1)}
\newcommand{\GEM}{\mathrm{GEM}(1)}
\newcommand{\Exp}{\mathrm{Exp}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ind}[1]{\mathbf{1}\{#1\}}
\newcommand{\eps}{\varepsilon}

\title[Cycle correlations in Luce and Mallows permutations]{Cycle Correlations in the Critical Window\\ of Luce and Mallows Permutations}
\author{Adam Guetz}
\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \texttt{\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}
\date{December 19, 2026}

\begin{document}

\begin{abstract}
How far does a cycle reach, and how likely is it to contain a second
specified label? Two proof candidates give common formulas for
Luce and Mallows permutations in the critical window. For fast-first Luce
permutations with rates proportional to $e^{-d_n i}$, take $d_n>0$,
$nd_n^2\to\varkappa^2\in(0,\infty)$ and $\tau=6\varkappa^2/\pi^2$.
For non-reversed Mallows permutations with $q=e^{-\delta_n}$, take
$\delta_n>0$, $n\delta_n^2\to\varkappa^2\in(0,\infty)$ and
$\tau=3\varkappa^2/\pi^2$.
For $0<y<x<1$, the cycle of $\lfloor nx\rfloor$ reaches
$\lfloor ny\rfloor$ or below with limiting probability $e^{-2\tau(x-y)}$.
The two labels share a cycle with half that limiting probability.
Averaging over the labels gives $(2\tau-1+e^{-2\tau})/(4\tau^2)$
as the limit of the expected sum of squared normalised cycle lengths.
The Luce argument averages the eligibility of a path's head at queries
of its own tail. The Mallows argument obtains the rate from the
overshoot of a logistic walk and separately rules out loss of mass to dust.
Monte Carlo comparisons suggest a common law for the ranked lengths,
with $\tau$ divided by four (the displacement variance multiplied by four)
for the reversed models.
A companion paper gives a proof candidate for this law in the two non-reversed models. One statistic of ranked masses misses the Poisson
segmentation prediction but fits a marked-arc heuristic at the largest size.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Take labels $\lfloor nx\rfloor$ and $\lfloor ny\rfloor$ with $0<y<x<1$.
The cycle of the higher label can pass below the lower one without
ever visiting it. How often does it include the lower label itself?
For fast-first Luce and non-reversed Mallows permutations in the
critical window, the two proof candidates below give the same answer.
The limiting probability of sharing a cycle is half the limiting
probability that the higher label's cycle reaches the lower one or below.

Gladkich and Peled located the transition for Mallows permutations
with $0<q<1$~\cite[abstract and Theorems~1.1 and~1.2]{GP}. The expected length
of the cycle of a given label is of order $\min\{(1-q)^{-2},n\}$.
When $n(1-q)^2\to\infty$ the largest cycle is $o(n)$ with high
probability, whereas for $n(1-q)^2\to0$ the ranked lengths divided
by $n$ converge to Poisson--Dirichlet$(1)$.

What happens between these regimes? Write $q=e^{-\delta_n}$ with
$\delta_n>0$ and $n\delta_n^2\to\varkappa^2\in(0,\infty)$, so
$n(1-q)^2\to\varkappa^2$. For a label $b$ with $b/n\to\alpha\in(0,1)$,
Gladkich and Peled~\cite[Section~5]{GP} suggest that the distance from
$b$ to the maximum of its cycle, scaled by $(1-q)^2$, has a limiting
law obtained by taking the minimum of an exponential variable and
$\varkappa^2(1-\alpha)$. Theorem~\ref{thm:mallows-window} gives this
form with rate $6/\pi^2$ and, by reflection, the corresponding law
on the left. These are separate one-sided limits. The joint law and
the constant in their microscopic-regime conjecture remain open.

For Luce permutations we describe the analogous transition using
independent exponential clocks $T_1,\dots,T_n$ of rates
$\theta_i=e^{\beta a(i)}$. Let $\sigma(i)$ be the finishing position
of label $i$. The finishing order has the Plackett--Luce
law~\cite{Luce,Plackett}. With the fast labels first, $a(i)=1-i/n$,
and with the fast labels last, $a(i)=i/n$. Write $d=\beta/n$ and
$w=1/d$, the width of the window of labels shuffled among themselves.
The companion paper~\cite{Cycles} shows that the normalised cycle
lengths converge to Poisson--Dirichlet$(1)$ exactly when $nd^2\to0$,
extending Long's universality theorem~\cite{Long}. The largest cycle
is $o(n)$ when $nd^2\to\infty$. In the critical window
$nd^2\to\varkappa^2\in(0,\infty)$ macroscopic cycles persist, the
expected sum of squared normalised lengths stays below $1/2$, and
no mass is lost to dust. For fast-first Luce and ordinary Mallows, the
companion paper~\cite{FV} gives a proof candidate for the full limit law:
the ranked atom masses of a time-averaged stationary Fleming--Viot process.
That paper uses estimates from our appendix. No result from it is needed here.

Write $L_1\ge L_2\ge\cdots$ for the cycle lengths, padded with zeros.
The statistic $\Phi_n=\E\sum_j(L_j/n)^2$ is the probability that two
independent uniform labels belong to one cycle. Put
$\tau=6\varkappa^2/\pi^2$ for fast-first Luce and
$\tau=3\varkappa^2/\pi^2$ for non-reversed Mallows.
For two fixed interior positions a distance $u>0$ apart, the limiting
probability of reaching the lower position or below is $e^{-2\tau u}$
in either model (Corollary~\ref{cor:fast-first-survival} and
Theorem~\ref{thm:mallows-window}). Summing the contributions from the two possible
orders of the labels cancels the factor $1/2$. The lower position can
vary over an interval of length $1-u$, giving
\[
 \Phi_n\longrightarrow h(\tau)=\int_0^1(1-u)e^{-2\tau u}\dd u
 =\frac{2\tau-1+e^{-2\tau}}{4\tau^2}.
\]

The two arguments follow an open path until it closes.
In Section~\ref{ss:twopoint} the fast-first Luce path can close only when
its own tail is queried. A coupling controls the effect of observing
its head at those times and leads to Corollary~\ref{cor:fast-first-survival}.
In Section~\ref{ss:mallows-window} a Mallows path closes when both
ends are chosen together. The distribution of a replacement endpoint
leads to a stopped logistic walk.
Section~\ref{sec:numerics} compares four models and tests predictions
beyond the second moment. No proof uses those measurements.
Section~\ref{sec:open} discusses what remains open.
Appendix~\ref{app:proofs} contains the longer arguments.

\section{The two-point function}\label{ss:twopoint}
Proposition~\ref{prop:twopoint} reduces the Luce two-point function to
survival of a cycle minimum in both arrangements. For fast labels first,
Proposition~\ref{prop:span} gives the scale of the total open span and
Proposition~\ref{prop:flux} isolates the averaging error for a marked path.
Theorem~\ref{thm:tail-averaging} controls that error. Separate arguments
give survival bounds and relate the second moment to the mass of cycles
closing in an interval. The longer proofs are in
Appendix subsections~\ref{app:proofs2} and~\ref{app:tail-averaging}.

We keep the setting of Sections~10.2
and~10.3 of~\cite{Cycles}: $d=d_n>0$, $nd_n^2\to\varkappa^2\in(0,\infty)$, $w=1/d$,
$R=\lceil Kw\log w\rceil$ and $N=\lfloor w^{19/10}\rfloor$, so that $R=o(N)$
and $N=o(n)$. For labels $a,b$ write $C_a$ for the cycle of $a$ and
\[
K_n(a,b)=\Pr(C_a=C_b),\qquad \Phi_n=\E\sum_j\Bigl(\frac{L_j}n\Bigr)^2 .
\]
With the fast labels first put $M_a=\min C_a$. With the fast labels last,
$n=2m+\omega$, let $\varrho(i)=\max(i,n+1-i)$ be the coordinate of the vertex
of label $i$ (\cite[Section~10.2]{Cycles}), and put
$M^\varrho_a=\min_{i\in C_a}\varrho(i)$. We use the exposures of
\cite[Section~10.3]{Cycles} and, from the proof of \cite[Lemma~10.6]{Cycles},
its stopping rule~(i)--(v). A \emph{switch} is stop~(iii): the heads of the
two marked paths are free rows allotted to the same part, and both have
deadline at least the largest free rank of that part, so that each head is
eligible for every remaining rank of the part and \cite[Lemma~10.2]{Cycles}
applies.

The first lemma is a technical input to the proof of
Proposition~\ref{prop:twopoint}: a marked path rarely closes within a short
window of cuts.

\begin{lemma}[Few closures in a short window]\label{lem:fewclosures}
For both arrangements, consider $H$ consecutive cuts inside the range of
\cite[Lemma~10.5]{Cycles}, and a marked path that is open at the first of them
(a singleton is allowed). Stop at the first failure of a count or supply
condition of \cite[Lemma~10.5]{Cycles} and, with the fast labels last, also at the
failures~(iv) of the proof of \cite[Lemma~10.6]{Cycles} and, at the start, if
the secondary queries scheduled in these $H$ cuts number more than
$\lceil H+2w\rceil$. Then the probability
that the marked path closes in these $H$ cuts before the stop is at most
$C(1/w+H/w^2)$. The same bound holds conditionally on any initial history
that passes these tests.
\end{lemma}

\begin{proposition}[Two points and one minimum]\label{prop:twopoint}
Let $nd_n^2\to\varkappa^2\in(0,\infty)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item With the fast labels first, uniformly over labels $a>b$ that satisfy the
hypotheses of \cite[Lemma~10.6]{Cycles} with the range $[R,n-R]$ of
\cite[Lemma~10.5]{Cycles} shrunk by $O(R)$ at each end,
\begin{equation}\label{eq:twopoint-min}
K_n(a,b)=\tfrac12\Pr(M_a\le b)+o(1).
\end{equation}
In particular this holds for $a=\lfloor nx\rfloor$, $b=\lfloor ny\rfloor$
whenever $0<y<x<1$.
\item With the fast labels last, uniformly over labels with
$\varrho(a)>\varrho(b)$ whose vertices satisfy the same hypotheses,
\begin{equation}\label{eq:twopoint-min-last}
K_n(a,b)=\tfrac12\Pr\bigl(M^\varrho_a\le\varrho(b)\bigr)+o(1).
\end{equation}
\item For a uniform label $U$ independent of $\sigma$,
\begin{equation}\label{eq:Phi-min}
\Phi_n=\E\frac{U-M_U}n+o(1)\quad\text{(fast first)},\qquad
\Phi_n=\E\frac{\varrho(U)-M^\varrho_U}m+o(1)\quad\text{(fast last)}.
\end{equation}
\end{enumerate}
So $\Phi_n$ converges along a sequence in the window if and only if the
corresponding expected distance to the cycle minimum does. This proposition alone
asserts neither limit.
\end{proposition}

With the fast labels first, at cut $j$ define the total span of the open
paths,
\begin{equation}\label{eq:span}
V_j=\sum_{P}\bigl(\mathrm{head}(P)-\mathrm{tail}(P)\bigr)
=\sum_{i>j}(i-j)\ind{\sigma(i)\le j}+\sum_{i\le j}(j-i)\ind{\sigma(i)>j},
\end{equation}
the first sum over the open paths that are not singletons. At cut $j$, exactly
those edges whose target rank exceeds $j$ have been revealed. The heads are
vertices $i>j$ whose outgoing edge remains unexposed, equivalently
$\sigma(i)\le j$; the tails are vertices $i\le j$ whose outgoing edge has been
revealed, equivalently $\sigma(i)>j$, while their incoming edge remains
unexposed. Subtracting the tail coordinates from the head coordinates gives
the identity. In particular $V_j$ is observable at cut $j$. Summing the
second form over all cuts, a label $i$ with $D_i=\sigma(i)-i$ contributes
$(D_i^2-D_i)/2$, and $\sum_iD_i=0$; hence, for every permutation,
$\sum_jV_j=\frac12\sum_i(\sigma(i)-i)^2$, and the same holds for the part of
$V_j$ carried by the paths of any one cycle, since the $D_i$ also sum to zero
over each cycle.

\begin{proposition}[The span of the open paths]\label{prop:span}
With the fast labels first and $nd_n^2\to\varkappa^2\in(0,\infty)$, for each
fixed $\eps\in(0,1/2)$,
\[
\sup_{\eps n\le j\le(1-\eps)n}\Bigl|d^2V_j-\frac{\pi^2}{12}\Bigr|\longrightarrow0
\qquad\text{in probability.}
\]
\end{proposition}

The span counts the endpoints of the open paths, not their vertices. A marked
path is selected through its own history and is not a uniform open path, so
the proposition does not by itself give the closing rate of a marked path.

Fix labels $a>b$ with the fast labels first. In the exposure, while the path
of $a$ is open let $A_j=\mathcal A(t_j)$ be the number of candidates of the
query of rank $j$, and let
\begin{equation}\label{eq:closing-prob}
q_j=\frac{\ind{\text{the tail of the path of $a$ is $j$ and its head is eligible for $j$}}}{A_j}
\end{equation}
be the conditional probability that this query closes it; $q_j=0$ for $j>a$.
Let $Q=Q_{n,a,b}$ be the law obtained by sampling the initial data with their
original law, running queries $n,n-1,\dots,a+1$ by the original conditional
rule, and then, at each query of ranks $j=a,a-1,\dots,b+1$, choosing the owner
by the original rule conditioned on not closing the path of $a$. If a closure
is forced, move to an absorbing dummy state of weight zero. Thus the original
law is preserved through the history just before query $a$, including the
assignments needed to determine its eligible candidates and marked path.

\begin{lemma}[A change of measure without closure]\label{lem:noclosure}
With the fast labels first,
\begin{equation}\label{eq:likelihood}
\Pr(M_a\le b)=\E_Q\prod_{j=b+1}^{a}(1-q_j).
\end{equation}
If moreover $a/n\to x$ and $b/n\to y$ with $0<y<x<1$, then under $Q$:
$\max_jq_j\to0$, $H_{a,b}:=\sum_{j=b+1}^aq_j$ is tight,
$\sum_jq_j^2\to0$, and $\sup_{b\le j\le a}|d^2V_j-\pi^2/12|\to0$, all in
probability.
\end{lemma}

\begin{hypothesis}[Averaging along a marked path]\label{hyp:averaging}
With the fast labels first, for every $\varkappa>0$, every $0<y<x<1$ and every
sequence with $nd_n^2\to\varkappa^2$, with $a=\lfloor nx\rfloor$ and
$b=\lfloor ny\rfloor$,
\[
H_{a,b}-\sum_{j=b+1}^{a}\frac1{V_j}\longrightarrow0\qquad\text{in $Q_{n,a,b}$-probability}.
\]
On the event $V_j=0$, which has $Q$-probability $o(1)$ by
Lemma~\ref{lem:noclosure}, any value may be used for $1/V_j$; $V_j$ may be taken
just before or just after the query, since the uniform concentration of
Lemma~\ref{lem:noclosure} covers both cuts.
\end{hypothesis}

By the last assertion of Lemma~\ref{lem:noclosure} (which rests on
Proposition~\ref{prop:span}), under $Q$,
\begin{equation}\label{eq:span-sum}
\sum_{j=b+1}^{a}\frac1{V_j}\longrightarrow\frac{12}{\pi^2}\varkappa^2(x-y)=2\tau(x-y),
\qquad\tau=\frac{6\varkappa^2}{\pi^2},
\end{equation}
so Hypothesis~\ref{hyp:averaging} says that the marked path closes, to first
order, at the reciprocal of the total open span. To justify this rate one must account for the persistence and
eligibility of endpoints and for selection through the path's history.

We now reduce Hypothesis~\ref{hyp:averaging} to a single statement about the
eligibility of the head of the marked path. Keep $a=\lfloor nx\rfloor$,
$b=\lfloor ny\rfloor$ with $0<y<x<1$ and the law $Q=Q_{n,a,b}$. At cut $j$,
just before the query of rank $j$, put
\[
\chi_j=\ind{\text{the tail of the path of $a$ is $j$}},\qquad
\iota_j=\ind{\text{the head of the path of $a$ is eligible for $j$}},
\]
so that $q_j=\chi_j\iota_j/A_j$ in~\eqref{eq:closing-prob}. Every free row $i$
is the head of exactly one open path; write $s_j(i)$ for its span, so that the
tail of that path is $i-s_j(i)\le j$, and $s_j(i)=0$ when the path is a
singleton. Summing over the set $\mathcal C_j$ of candidates for rank $j$, put
\[
\mathcal O_j=\sum_{i\in\mathcal C_j}(i-j),\qquad
\mathcal D_j=\sum_{i\in\mathcal C_j}\bigl(j-i+s_j(i)\bigr),\qquad
\mathcal W_j=\sum_{i\in\mathcal C_j}s_j(i),
\]
so that $\mathcal D_j=\mathcal W_j-\mathcal O_j$ and $0\le\mathcal W_j\le V_j$:
$\mathcal W_j$ is the part of the total open span $V_j$ that belongs to paths
with an eligible head.

\begin{proposition}[The eligible-span flux]\label{prop:flux}
With the fast labels first, $nd_n^2\to\varkappa^2\in(0,\infty)$ and $a,b$ as
above, in $Q$-probability,
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\displaystyle\sum_{j=b+1}^{a}\frac{\chi_j\mathcal W_j}{A_jV_j}
\longrightarrow2\tau(x-y)$, with $\tau=6\varkappa^2/\pi^2$;
\item $\displaystyle H_{a,b}-\sum_{j=b+1}^{a}\frac1{V_j}
=\sum_{j=b+1}^{a}\frac{\chi_j}{A_j}\Bigl(\iota_j-\frac{\mathcal W_j}{V_j}\Bigr)+o_Q(1)$.
\end{enumerate}
In particular Hypothesis~\ref{hyp:averaging} holds if and only if the last sum
tends to zero in $Q$-probability for every $\varkappa$, $x$ and $y$ and every
sequence with $nd_n^2\to\varkappa^2$.
\end{proposition}

In part~(b) we observe the head only when its own tail is queried.
These times depend on the exposed matching. On the regular event each
term is $O(1/w)$, but there are $O_Q(w)$ nonzero terms, so the size
bound alone does not give convergence to zero.

\begin{theorem}[Averaging at tail queries]\label{thm:tail-averaging}
With the fast labels first, let $d_n>0$, $nd_n^2\to\varkappa^2\in(0,\infty)$,
$0<y<x<1$, $a=\lfloor nx\rfloor$ and $b=\lfloor ny\rfloor$.
Under $Q_{n,a,b}$,
\[
 \sum_{j=b+1}^a\frac{\chi_j}{A_j}
   \left(\iota_j-\frac{\mathcal W_j}{V_j}\right)
 \longrightarrow 0
 \qquad\text{in probability}.
\]
In particular Hypothesis~\ref{hyp:averaging} holds.
\end{theorem}

Appendix~\ref{app:tail-averaging} first controls the error up to closure
under the original law (Lemma~\ref{lem:tail-stopped}). A one-way
likelihood bound then gives the theorem under $Q$.
Together with~\eqref{eq:span-sum}, this averaging result supplies the
hazard limit in the next theorem.

\begin{theorem}[The two-point function, conditionally]\label{thm:twopoint-conditional}
With the fast labels first and $nd_n^2\to\varkappa^2\in(0,\infty)$, put
$\tau=6\varkappa^2/\pi^2$. Suppose that for every $0<y<x<1$
\begin{equation}\label{eq:hazard-limit}
H_{\lfloor nx\rfloor,\lfloor ny\rfloor}\longrightarrow2\tau(x-y)
\qquad\text{in $Q$-probability},
\end{equation}
which holds under Hypothesis~\ref{hyp:averaging}. Then
\[
\E\sum_j\Bigl(\frac{L_j}n\Bigr)^2\longrightarrow h(\tau):=\int_0^1(1-u)e^{-2\tau u}\dd u
=\frac{2\tau-1+e^{-2\tau}}{4\tau^2}=\tfrac12\E e^{-2\tau|U-V|},
\]
with $U,V$ independent and uniform on $[0,1]$, and
$K_n(\lfloor nx\rfloor,\lfloor ny\rfloor)\to\frac12e^{-2\tau|x-y|}$ for
$x\ne y$ in $(0,1)$. The function $h$ is continuous and strictly decreasing on
$(0,\infty)$, with $h(0+)=1/2$ and $h(\infty)=0$; moreover
$h(\tau)=\frac12-\frac\tau3+O(\tau^2)$ as $\tau\to0$ and
$h(\tau)=\frac1{2\tau}-\frac1{4\tau^2}+O(e^{-2\tau}/\tau^2)$ as $\tau\to\infty$.
\end{theorem}

\begin{proof}
Under Hypothesis~\ref{hyp:averaging}, \eqref{eq:span-sum}
gives~\eqref{eq:hazard-limit}. By Lemma~\ref{lem:noclosure},
$\sum_jq_j^2\to0$ and $\max_jq_j\to0$ in $Q$-probability; on
$\{\max_jq_j\le1/2\}$,
$\bigl|\sum_j\log(1-q_j)+H_{a,b}\bigr|\le2\sum_jq_j^2$. So the product
in~\eqref{eq:likelihood}, which lies in $[0,1]$, converges in $Q$-probability,
and then in $Q$-mean, to $e^{-2\tau(x-y)}$. By~\eqref{eq:likelihood}
and~\eqref{eq:twopoint-min}, $K_n(\lfloor nx\rfloor,\lfloor ny\rfloor)
\to\frac12e^{-2\tau(x-y)}$ for $y<x$, and by symmetry for $x\ne y$. Regard
$(x,y)\mapsto K_n(\lfloor nx\rfloor,\lfloor ny\rfloor)$ as a function on
$[1/n,1+1/n)^2$, bounded by one; up to a set of measure $O(1/n)$ this is
$[0,1]^2$, and the diagonal and the boundary have measure zero, so bounded
convergence and~\cite[(2.1)]{Cycles} give
$\Phi_n\to\frac12\int_0^1\int_0^1e^{-2\tau|x-y|}\dd x\dd y=h(\tau)$.

The integral form gives continuity, $h(0+)=1/2$, $h(\infty)=0$ and
$h'(\tau)=-2\int_0^1u(1-u)e^{-2\tau u}\dd u<0$. The expansions follow from the
closed form.
\end{proof}

\begin{corollary}[Fast-first survival]\label{cor:fast-first-survival}
Under the hypotheses of Theorem~\ref{thm:tail-averaging}, with
$\tau=6\varkappa^2/\pi^2$,
\[
 \Pr(M_a\le b)\to e^{-2\tau(x-y)},\qquad
 K_n(a,b)\to\tfrac12 e^{-2\tau(x-y)},\qquad
 \Phi_n\to h(\tau).
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:tail-averaging}, Proposition~\ref{prop:flux}
and~\eqref{eq:span-sum} give~\eqref{eq:hazard-limit}. The survival
limit follows from~\eqref{eq:likelihood} as in the proof of
Theorem~\ref{thm:twopoint-conditional}, which gives the other two limits.
\end{proof}

For comparison, the following bounds use only the flux and geometric
estimates together with the closure bound of \cite{Cycles}. They also
constrain the share of span carried by eligible heads.

Let $Z=G+\gamma$ as in the proof of Proposition~\ref{prop:span}, so
that $\Pr(Z>v)=\exp(-e^{v-\gamma})$, and put
\[
m_+=\E Z_+=\int_0^\infty\Pr(Z>v)\dd v=E_1(e^{-\gamma}),\qquad
e_1=\Pr(Z<0)=1-e^{-e^{-\gamma}},
\]
where $E_1(z)=\int_z^\infty s^{-1}e^{-s}\dd s$ is the exponential integral, and
\[
F(u)=\int_0^u\Pr(Z>v)\dd v,\qquad\Psi(u)=\int_0^uv\,\Pr(Z>v)\dd v\qquad(0\le u\le\infty).
\]
The function $F$ is continuous and strictly increasing from $0$ to
$F(\infty)=m_+$, and $\Psi(\infty)=\frac12\E Z_+^2$. Since $\E Z=0$,
$m_+=\E Z_-=\int_0^\infty\Pr(G\le-\gamma-u)\dd u$, and with the density
$\phi$ of $G$,
\begin{equation}\label{eq:heads-gap}
m_+-e_1=\int_0^\infty\bigl[\Pr(G\le-\gamma-u)-\phi(-\gamma-u)\bigr]\dd u
=\int_0^\infty\Pr(G_2\le-\gamma-u)\dd u>0,
\end{equation}
where $G_2$ is the logarithm of a gamma variable of shape two. So
$u_*=F^{-1}(e_1)$ and $u_-=F^{-1}(m_+-e_1)$ are well defined and finite. Put
\[
\kappa_-=m_++\Psi(u_*),\qquad
\kappa_+=m_++\tfrac12\E Z_+^2-\Psi(u_-),\qquad
c_{**}=\frac{\pi^2}{6\kappa_-}.
\]
Numerically $m_+\approx0.49153$, $e_1\approx0.42962$, $u_*\approx1.18222$,
$\kappa_-\approx0.69659$, $\kappa_+\approx0.78548$ and
$c_{**}\approx2.36142$. These decimals, and those after the proposition, are
approximations for orientation; the statements use the exact constants.

\begin{proposition}[Bounds on the survival of the minimum]\label{prop:survival-bounds}
With the fast labels first and $nd_n^2\to\varkappa^2\in(0,\infty)$, let
$0<y<x<1$, $a=\lfloor nx\rfloor$, $b=\lfloor ny\rfloor$ and
$\tau=6\varkappa^2/\pi^2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\eta>0$,
$Q\bigl(\sum_{j=b+1}^a\chi_j/A_j>c_{**}\tau(x-y)+\eta\bigr)\to0$; in
particular $Q\bigl(H_{a,b}>c_{**}\tau(x-y)+\eta\bigr)\to0$.
\item $\displaystyle e^{-c_{**}\tau(x-y)}\le\liminf_n\Pr(M_a\le b)
\le\limsup_n\Pr(M_a\le b)\le e^{-c_{\rm cl}\varkappa^2(x-y)}$, where
$c_{\rm cl}>0$ is the absolute closure constant of the proof of
\cite[Theorem~2.8]{Cycles}.
\item $\displaystyle h(c_{**}\tau/2)\le\liminf_n\Phi_n\le\limsup_n\Phi_n
\le h(c_{\rm cl}\varkappa^2/2)$, with $h$ as in
Theorem~\ref{thm:twopoint-conditional}, and
$\limsup_n\bigl(\tfrac12-\Phi_n\bigr)\le c_{**}\tau/6$.
\item For every $\eta>0$, with $Q$-probability tending to one,
$\dfrac{12\kappa_-}{\pi^2}-\eta\le\dfrac{\mathcal W_j}{V_j}
\le\dfrac{12\kappa_+}{\pi^2}+\eta$ for every $b\le j\le a$.
\end{enumerate}
\end{proposition}

Compare the exponent $2\tau(x-y)$ of Corollary~\ref{cor:fast-first-survival}
with $c_{**}\tau(x-y)$ in the lower bound in (b). The upper bound
in (c) on the deficit from $1/2$ has coefficient
$c_{**}/6\approx0.39357$, compared with the limiting small-$\tau$
coefficient $1/3$.

The constant $c_{\rm cl}$ is not
explicit. In~(d) the endpoints are approximately $0.84695$ and $0.95503$:
the share of the open span that belongs to paths with an eligible head is
confined to this interval, but the proposition does not show that it
converges. With Proposition~\ref{prop:flux}(a), part~(d) also bounds
$\sum_j\chi_j/A_j$ from below by
$\bigl(\pi^2/(6\kappa_+)\bigr)\tau(x-y)-o_Q(1)$, and $A_j/w\to1$ uniformly
by~\eqref{eq:cand-centring}; so the number of queries of the tail of the
marked path, divided by $w$, lies asymptotically between
$(\pi^2/(6\kappa_+))\tau(x-y)$ and $c_{**}\tau(x-y)$, in $Q$-probability;
the lower coefficient is approximately $2.09418$.

The proof is in Appendix~\ref{app:proofs}. Its one new ingredient is a rearrangement bound on the
tail compensator~\eqref{eq:compensator}: every candidate at or below a cut is a singleton, and the
candidates above it head paths with distinct tails, so the compensator is at least what it would be if
the eligible heads were matched to the shallowest tails. The eligibility of the head of the marked
path is not used.

The window values are also constrained for either arrangement.

\begin{remark}[Constraints for both arrangements]\label{rem:twopoint-constraints}
For either arrangement, every subsequential limit of $\Phi_n$ along
$nd_n^2\to\varkappa^2$ lies in
$\bigl[a\min(1,\varkappa^{-2}),\,\min\bigl(A\min(1,\varkappa^{-2}),\tfrac12-\Delta(\varkappa)\bigr)\bigr]$
for absolute $a,A>0$ and some $\Delta(\varkappa)>0$, by Theorems~2.1
and~2.8 of~\cite{Cycles}. These values tend to zero as $\varkappa\to\infty$, and to
$1/2$ as $\varkappa\to0$: if $\varkappa_k\to0$ and $v_k$ is a subsequential
value at $\varkappa_k$, choose $n_k\ge k$ and $d_k$ with
$|n_kd_k^2-\varkappa_k^2|<1/k$ and $|\Phi_{n_k}-v_k|<1/k$; then
$n_kd_k^2\to0$, and \cite[Theorem~2.2]{Cycles} gives $\PD$, under which the
bounded continuous functional $\sum_jx_j^2$ has mean $1/2$. With the fast
labels first, Proposition~\ref{prop:survival-bounds}(c) puts every
subsequential limit in $[h(c_{**}\tau/2),\,h(c_{\rm cl}\varkappa^2/2)]$,
with $c_{**}$ explicit. Since
$\frac s3-\frac{s^2}6\le\frac12-h(s)\le\frac s3$ for $s\ge0$, every limit
point of $(\frac12-\Phi_n)/\tau$, as $n\to\infty$ and then $\varkappa\to0$,
lies in $[\pi^2c_{\rm cl}/36,\,c_{**}/6]$ by the bounds alone.
For fast labels first, Corollary~\ref{cor:fast-first-survival} gives the
unique limit $h(\tau)$ and
$(1/2-h(\tau))/\tau\to1/3$ as $\tau\downarrow0$.
Uniqueness at fixed positive $\varkappa$ remains open for fast labels last.
\end{remark}

A weaker statement than Hypothesis~\ref{hyp:averaging} suffices for the limit
$h(\tau)$, and it can be put in a form with no marked path and no change of
measure.

\begin{lemma}[Surviving labels and closing mass]\label{lem:closing-mass}
With the fast labels first, for $0\le j\le n$ let
$N_j=\#\{a>j:M_a\le j\}$ be the number of labels above $j$ whose cycle
reaches $j$ or below, and let $f(j)=\sum_a\Pr(M_a=j)$ be the expected number
of labels whose cycle has minimum $j$. For every permutation,
\begin{equation}\label{eq:surviving-recurrence}
N_{j-1}=N_j+1-|C_j|\,\ind{M_j=j}\quad(1\le j\le n),\qquad
\sum_{j=0}^{n-1}N_j=\sum_{a=1}^n(a-M_a).
\end{equation}
Fix $\tau>0$ and put $s(y)=(1-e^{-2\tau(1-y)})/(2\tau)$. Along any sequence
$n\to\infty$ the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\E N_{\lfloor ny\rfloor}/n\to s(y)$ for every $y\in(0,1)$;
\item for all $0<y_1<y_2<1$,
$\displaystyle\frac1n\sum_{\lfloor ny_1\rfloor<j\le\lfloor ny_2\rfloor}
\Bigl(f(j)-\frac{2\tau}n\,\E N_j\Bigr)\longrightarrow0$.
\end{enumerate}
If $nd_n^2\to\varkappa^2$ and $\tau=6\varkappa^2/\pi^2$, then the limit
$\Pr(M_{\lfloor nx\rfloor}\le\lfloor ny\rfloor)\to e^{-2\tau(x-y)}$ for all
$0<y<x<1$ implies~\textup{(i)}, and~\textup{(i)} implies
$\Phi_n\to h(\tau)$.
\end{lemma}

The proof is in Appendix~\ref{app:proofs}.

\begin{corollary}[Closing mass]\label{cor:closing-mass}
With the fast labels first, $nd_n^2\to\varkappa^2\in(0,\infty)$ and
$\tau=6\varkappa^2/\pi^2$, both statements of
Lemma~\ref{lem:closing-mass} hold.
\end{corollary}
\begin{proof}
Apply the implication from survival to \textup{(i)} in
Lemma~\ref{lem:closing-mass} to Corollary~\ref{cor:fast-first-survival},
then use the equivalence with \textup{(ii)} in the lemma.
\end{proof}

The balance in (ii) is an average over each fixed macroscopic interval of cuts.
It leaves the individual closing masses $f(j)$ undetermined.

\section{Non-reversed Mallows permutations}\label{ss:mallows-window}

Give $\sigma\in S_n$ probability proportional to $q^{\operatorname{inv}(\sigma)}$
as in~\cite{Mallows}. Keep $K_n$ and $\Phi_n$ for this law and write
$M_a=\min C_a$ and, locally, $D_a=\max C_a$.
Let $\overline\nabla$ be the space of nonincreasing nonnegative sequences
with sum at most one, with coordinatewise convergence. Missing mass is
called dust. The proof candidate below gives the same function $h$ as
Corollary~\ref{cor:fast-first-survival} by a different argument.

\begin{theorem}[The Mallows window]\label{thm:mallows-window}
Let $q=e^{-\delta_n}$, $\delta_n>0$, $n\delta_n^2\to\varkappa^2\in(0,\infty)$
and $\tau=3\varkappa^2/\pi^2$. For each fixed $0<\eps<1/2$,
uniformly for $\eps n\le b<a\le(1-\eps)n$,
\begin{align*}
 \Pr(D_b\ge a)&=e^{-2\tau(a-b)/n}+o(1),\\
 \Pr(M_a\le b)&=e^{-2\tau(a-b)/n}+o(1),\\
 K_n(a,b)&=\tfrac12\Pr(M_a\le b)+o(1).
\end{align*}
For a uniform label $U$ independent of $\sigma$,
\[
 \Phi_n=\E[(U-M_U)/n]+o(1)
 \longrightarrow h(\tau)=\frac{2\tau-1+e^{-2\tau}}{4\tau^2}<\tfrac12 .
\]
Moreover,
\[
 \lim_{\eta\downarrow0}\limsup_n
 \E\frac1n\sum_C |C|\ind{|C|\le\eta n}=0,
\]
where the sum is over cycles. Every subsequential distributional limit in
$\overline\nabla$ has total mass one almost surely and differs from $\PD$.
\end{theorem}

The two-point estimate includes adjacent distinct labels. Near the diagonal
its $o(1)$ error need not vanish at finite $n$.
On the diagonal $K_n(a,a)=1$.

For $b/n\to\alpha\in(0,1)$ this gives
$(1-q)^2(D_b-b)\Rightarrow\min\{X,\varkappa^2(1-\alpha)\}$
with $X$ exponential of rate $6/\pi^2$. Indeed, for $0<x<\varkappa^2(1-\alpha)$
take $a=b+\lfloor x/(1-q)^2\rfloor+1$ and use $(1-q)/\delta_n\to1$.
At zero take $a=b+1$, and above the truncation use $D_b\le n$.
Reflection replaces $D_b-b$ by $b-M_b$ and $1-\alpha$ by $\alpha$.
These limits are of the one-sided truncated form suggested in
\cite[Section~5]{GP}, with rate $6/\pi^2$. This does not identify the
constant in their microscopic-regime conjecture. The dependence of the
two extremes remains open.

\smallskip
\noindent\textit{How an arc closes.}
In the diagonal exposure of Gladkich and Peled~\cite{GP}, cut $t$
reveals the permutation graph in $[t]^2$.
For $t\ge b$, the cycle of $b$ reaches beyond $t$ exactly when $b$
lies on an open path, or arc.
At the next step the new vertex can take an incoming edge from an
old head and send an outgoing edge to an old tail.
Given the square, these choices are independent and either can be empty.
Choosing both ends of the marked arc closes it.
If just its head is chosen, the new head is the new vertex or the
far end of the arc whose tail was chosen.

\smallskip
\noindent\textit{Replacement.}
Write $\delta=\delta_n$ and call $\delta(t-i)$ the age of endpoint $i$.
In the bulk, an endpoint of age $x$ is chosen with probability
$\delta r(x)+o_{\Pr}(\delta)$, where $r(x)=(1+e^{-x})^{-1}$
(Lemma~\ref{lem:mw-crossings}).
For a selected head, form a measure by placing each tail's selection
probability at $x+\delta$, where $x$ is the current age of the head
on that tail's arc. Put the mass of the empty choice at zero.
This measure includes the marked arc's own tail, whose contribution
must be removed when accounting for survival.
What law do these weights give in the limit?
For a walk $S$ from zero with independent standard logistic increments,
let $T$ be its first strict descent below zero.
The answer is the law $\rho$ of $S_{T-1}$, the last position before
descent.
To see why, first restrict attention to short arcs near the cut.
As the truncations grow, the local edge estimates yield the walk
densities along the arc and a final factor for the step below zero.
The empty choice accounts for the atom at zero, and almost sure
descent lets the truncations be removed
(Lemmas~\ref{lem:mw-descent} and~\ref{lem:mw-replacement}).

\smallskip
\noindent\textit{Mixing.}
Compare the two ages with independent chains that advance by $\delta$
unless they draw a fresh age from $\rho$, with reset probability
$\delta r(x)$ at age $x$.
Since $r\ge1/2$ on the half-line, a common reset couples two copies
of a single chain on the scale of $\delta^{-1}$ steps.
The mean time between resets, measured in units of $\delta$ per step,
tends to the mean overshoot $\E[-S_T]=\pi/\sqrt6$.
Its reciprocal gives the limiting stationary mean of $r$, so the
stationary mean of the product for the independent pair tends to
$6/\pi^2$ (Lemma~\ref{lem:mw-mixing}).

\smallskip
\noindent\textit{Survival.}
Let $I_t$ indicate that the marked arc is open and let $X_t,Y_t$ be
its ages, arbitrary after closure.
The loss of survival probability in one step is
$\delta^2\{\E[I_t r(X_t)r(Y_t)]+o(1)\}$.
The replacement estimate controls the expected bounded Lipschitz
distance at each deterministic bulk cut, uniformly in the cut.
Multiplying the error by the history-dependent $I_t\le1$ preserves
that control without conditioning on future survival.
Once $\lfloor L/\delta\rfloor$ steps have elapsed, compare the two
ages with the independent chains over just the last such interval.
For fixed $L$, the errors in propagating the product test with survival
weights sum to $o(1)$, while survival changes by only $O(L\delta)$.
Thus mixing replaces the expectation in the loss formula by
$(6/\pi^2)\Pr(D_b>t)$ with vanishing error as $n\to\infty$ and
then $L\to\infty$.
Bounding closures directly in the initial interval and iterating the
survival recursion gives Lemma~\ref{lem:mw-survival}.
Reflection gives the minimum law, and a separate exchange of outgoing
edges at two nearby heads gives the factor $1/2$
(Lemma~\ref{lem:mw-exchange}).

\smallskip
\noindent\textit{Dust.}
Contract the open arcs at a cut, weighting each by its number
of vertices, and trace the completed cycles from one arc to the next.
The following lemma bounds the expected total weight of small cycles
in this permutation.

\begin{lemma}[Completion with bounded swap ratios]\label{lem:mw-weight}
On permutations of a finite
set of indices let the law have positive probabilities, with every exchange
of two outgoing destinations changing probability by a factor at most $B\ge1$.
Give the indices fixed nonnegative weights $w_i$ with total $W$ and write
$w(C)$ for a cycle's weight. Then for $s>0$,
\[
 \E\sum_C w(C)\one_{\{w(C)\le s\}}\le 2Bs .
\]
\end{lemma}

On cuts with $\delta m_t\le2$, where $m_t$ counts the open arcs,
the trace has swap ratios bounded by $e^4$.
A trace cycle weighs at most the size of its completed cycle.
Appendix~\ref{app:mallows-window} applies the lemma at the right ends
of short bulk intervals and separately bounds the chance that a label's
cycle has already closed by its interval's end.

\section{Numerical observations and conjectures}\label{sec:numerics}

Proposition~\ref{prop:displacement} and
Corollary~\ref{cor:empirical-variance} justify the Luce normalisation
in Observation~\ref{obs:mallows} (see Appendix~\ref{app:proofs3}).
The proof of Proposition~\ref{prop:span} uses $\E Z^2=\pi^2/6$.
We distinguish the limits covered by the proof candidates from
predictions based on simulation alone.

We report descriptive Monte Carlo means over independent samples of
the permutation. Cycle statistics within a sample are dependent.
We give standard errors only where they were recorded.
Write $\varkappa=\beta/\sqrt n$, so that $\varkappa^2=nd^2$.

\subsection{The longest cycle across the threshold}
With the fast labels last, the mean of $L_1/n$ at fixed $\varkappa$, over $40$
samples at each of $n=500$, $2000$ and $8000$, ranges as follows across the
three sizes (each entry is the range over $n$):
\begin{center}
\small\begin{tabular}{lcccccc}
\toprule
$\varkappa$ & 0.5 & 1 & 2 & 4 & 8 & 16\\
\midrule
$\E L_1/n$ & 0.61--0.67 & 0.56--0.63 & 0.48--0.56 & 0.28--0.35 & 0.135--0.146 & 0.044--0.060\\
\bottomrule
\end{tabular}
\end{center}
These are ranges of descriptive sample means, without a calibrated test of
agreement across sizes. For comparison, $\E L_1/n$ under $\PD$ is about
$0.624$.

\subsection{The critical window}
The Luce size sweep used $n=2000$, $8000$, $32\,000$ and $128\,000$ with
$400$ samples per cell. The separate Mallows and reversed-Mallows sweep used
$n=8000$ with $400$ samples and $n=32\,000$ with $300$ samples per cell.
The matched four-model table below uses $n=32\,000$ and $600$ samples per
model and parameter value. These are descriptive comparisons; no
simultaneous test of agreement across the cells is reported.

\begin{observation}[One curve in $\varkappa$]
For Luce permutations at fixed $\varkappa$, the means of $L_1/n$, $L_2/n$,
$\sum_j(L_j/n)^2$, the mass $\mathcal M$ in cycles longer than $n/100$ and the
number of such cycles are descriptively similar across the four sizes.
This comparison does not establish convergence or equality of the laws.
\end{observation}

\begin{observation}[Not $\PD$ on a fraction]
Write $\mathcal M=n^{-1}\sum_{j:L_j>n/100}L_j$ for the fraction of labels in
cycles longer than $n/100$. After renormalising these cycles, the means of
$L_1/(n\mathcal M)$ and
$\sum_{j:L_j>n/100}(L_j/(n\mathcal M))^2$ fall below the $\PD$ values $0.624$
and $1/2$ already where $\mathcal M\approx0.93$. This numerically argues
against ``$\PD$ on the macroscopic part'' as a description of the window;
it is not a proof of the limiting law.
\end{observation}

\begin{observation}[Boundaries]
The mean of $|C_s|/n$ is lower for labels near the ends of $[1,n]$: for
example $0.32$ at the ends and $0.39$ in the middle, with the fast labels
first at $\varkappa=1$.
\end{observation}

\begin{observation}[Folding]\label{obs:folding}
At the tested values, the reported global cycle summaries for the fast-last
permutation at $\varkappa$ are close to those for the fast-first permutation at
$\varkappa/2$, and the reported positional profiles suggest folding at $n/2$.
Heuristically, the fast-last permutation is the reversal composed with a
local shuffle. Let $s^2$ be the displacement variance and $\tau=n/s^2$, as in
Observation~\ref{obs:mallows} below. In the folded coordinate $\min(i,n-i)$
the domain has length $n/2$, and one effective step of the folded walk
consists of two displacements, one to the other side and one back, so its
variance is about $2s^2$. Hence $\tau_{\rm eff}=(n/2)/(2s^2)=\tau/4$, which,
since $\tau$ is proportional to $\varkappa^2$, is consistent with
$\varkappa\mapsto\varkappa/2$.
\end{observation}

The normalisation in the next observation rests on the variance of the
displacement of a label in the bulk. For the fast-first Luce permutation it
is the following proposition; write $D_i=\sigma(i)-i$, and
let $\gamma$ be Euler's constant.

\begin{proposition}[Displacement of a bulk label]\label{prop:displacement}
Take the fast labels first, let $G=\log E$ with $E\sim\Exp(1)$, so that
$\E G=-\gamma$ and $\Var G=\pi^2/6$, and let $G_i=\log E_i$ be the noise of
label $i$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item For all $n\ge1$, $i\in[n]$ and $d>0$,
\begin{equation}\label{eq:displacement-L2}
\bigl\|dD_i-(G_i+\gamma)\bigr\|_2\le\sqrt{2d}+2d+2e^{-d(n-i)/2}+2e^{-d(i-1)/2},
\end{equation}
where $\|X\|_2=(\E X^2)^{1/2}$.
\item Let $d_n\to0$, and let $i_n\in[n]$ be deterministic labels with
$d_n\min(i_n-1,n-i_n)\to\infty$. Then
\[
d_nD_{i_n}\Longrightarrow G+\gamma,\qquad
d_n^2\Var(D_{i_n})\longrightarrow\frac{\pi^2}6 .
\]
\end{enumerate}
\end{proposition}

Part (b) needs no condition on $nd_n^2$, so it applies in the critical window
$nd_n^2\to\lambda\in(0,\infty)$ as well; for example, labels with
$\min(i_n,n-i_n)\ge Kd_n^{-1}\log(1/d_n)$ for a fixed $K>0$ qualify. Part (b) concerns deterministic labels
in the bulk; the empirical variance of $\sigma(i)-i$ pooled over all labels,
boundary labels included, follows from part (a) by averaging, in
Corollary~\ref{cor:empirical-variance} below.

Part (a) holds for every label, with no margin condition, so it also
controls the displacement averaged over all labels, boundary labels
included.

\begin{corollary}[Empirical displacement variance]\label{cor:empirical-variance}
Take the fast labels first. There is an absolute constant $C$ such that for
all $n\ge1$ and $0<d\le1$
\[
\E\,\Bigl|\frac{d^2}n\sum_{i=1}^n(\sigma(i)-i)^2-\frac{\pi^2}6\Bigr|
\le C\Bigl(\sqrt d+\frac1{nd}+\frac1{\sqrt n}\Bigr).
\]
In particular, if $d_n\to0$ and $nd_n\to\infty$, then
$\frac{d_n^2}n\sum_i(\sigma(i)-i)^2\to\pi^2/6$ in $L^1$. Since
$\sum_i(\sigma(i)-i)=0$, this is the empirical variance of the
displacements.
\end{corollary}

\begin{observation}[Comparison at matched displacement variance]\label{obs:mallows}
Let $s^2$ be the variance of the displacement $\sigma(i)-i$ of a label in the
bulk of a non-reversed model. For the fast-first Luce permutation
$s^2d^2\to\pi^2/6$, the variance of a Gumbel variable;
Proposition~\ref{prop:displacement} gives this for every deterministic
label in the bulk, and Corollary~\ref{cor:empirical-variance} for the
empirical variance over all labels, which is what was measured
($1.639$). For the Mallows permutation~\cite{Mallows} with $q=e^{-\delta}$, $\delta>0$,
whose cycle structure Gladkich and Peled~\cite{GP} studied, $s^2\delta^2\to\pi^2/3$, the
variance of a logistic variable (measured: $3.28$). For a reversed model
(fast-last Luce, reversed Mallows) we let $s^2$ be the displacement variance
of its non-reversed counterpart with the same parameter. Where only the limit
of $n/s^2$ matters, as in Conjecture~\ref{conj:window}, $s^2$ may be taken to
be its limiting value, $\pi^2/(6d^2)$ for Luce and $\pi^2/(3\delta^2)$ for
Mallows; for Luce the empirical variance of
Corollary~\ref{cor:empirical-variance} gives the same limit. Let
$\tau_{\rm raw}=n/s^2$, and put $s_{\rm eff}^2=s^2$ for the non-reversed
models and $s_{\rm eff}^2=4s^2$ for the reversed ones, so that
\[
\tau=\frac n{s_{\rm eff}^2}=
\begin{cases}\tau_{\rm raw}&\text{(non-reversed)},\\
\tau_{\rm raw}/4&\text{(reversed)}.\end{cases}
\]
The factor four is the folding heuristic of
Observation~\ref{obs:folding}. The table lists all four models at the same
$\tau$, and at these matched values the
reported means of $L_1/n$, $L_2/n$, $L_3/n$, $\sum_j(L_j/n)^2$,
$\mathcal M$ and the number of cycles longer than $n/100$ are descriptively
close:
\begin{center}
\begin{tabular}{ccccc}
\toprule
$\tau$ & $\E L_1/n$ (four models) & $\E\sum_j(L_j/n)^2$ & mass $>n/100$ & \# cycles $>n/100$\\
\midrule
0.25 & 0.570--0.581 & 0.424--0.432 & 0.957 & 6.0--6.2\\
1 & 0.442--0.463 & 0.281--0.298 & 0.917--0.919 & 8.9--9.1\\
2 & 0.328--0.335 & 0.183--0.188 & 0.884--0.887 & 11.5--11.8\\
4 & 0.229--0.232 & 0.110--0.112 & 0.841--0.843 & 14.7--15.0\\
8 & 0.142--0.148 & 0.058--0.060 & 0.774--0.778 & 18.8--19.1\\
16 & 0.086--0.089 & 0.030--0.031 & 0.678--0.685 & 23.3--23.7\\
\bottomrule
\end{tabular}
\end{center}
Figure~\ref{fig:window} shows the same comparison, model by model, from an
independent rerun with standard errors.
\end{observation}

For fast-first Luce and non-reversed Mallows the proof candidates in
Corollary~\ref{cor:fast-first-survival} and Theorem~\ref{thm:mallows-window}
explain the agreement of the second moments in the limit. They give
no finite-size error bound for the table. The agreement of the other
statistics and the factor four for the reversed models remain numerical.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/window_collapse.pdf}
\caption{Monte Carlo evidence for the critical window, from an independent rerun of
the design of the table: $n=32\,000$, $600$ independent permutations per
model and value of $\tau$, error bars of two standard errors over
permutations. All models are plotted at $\tau=n/s_{\rm eff}^2$, that is
$\tau=n/s^2$ for the non-reversed models and $\tau=n/(4s^2)$ for the
reversed ones, as in Observation~\ref{obs:mallows};
markers are offset slightly in $\tau$ for legibility. (A) $\E L_1/n$ and
(B) $\E H_2$, $H_2=\sum_j(L_j/n)^2$, with their $\PD$ values $0.624$ and
$1/2$. (C) $\tau\,\E H_2=\E|C_U|/s_{\rm eff}^2$, with the line $1/2$
discussed in Remark~\ref{rem:half}. The simultaneous limit above the
threshold is conjectural. (D) $\E L_1/n$ for the
fast-first Luce permutation at $n=2000$, $8000$ and $32\,000$. The rerun
differs from the table above by Monte Carlo error, up to about three
standard errors in a few cells. This is descriptive evidence for
Conjecture~\ref{conj:window}, not a proof.}
\label{fig:window}
\end{figure}

The natural space for the conjecture is the ranked subprobability simplex
$\overline\nabla$ of \cite[Theorem~2.10]{Cycles}, with coordinatewise
convergence, which is compact; the missing mass $1-\sum_jx_j$ would be dust.
For both Luce arrangements \cite[Theorem~2.10]{Cycles} rules out dust.
Theorem~\ref{thm:mallows-window} gives the same conclusion for non-reversed
Mallows. The reversed Mallows case remains open, so the conjecture is
stated on $\overline\nabla$.

\begin{conjecture}[Universality in the critical window]\label{conj:window}
There is a one-parameter family $(\Lambda_\tau)_{\tau>0}$ of laws on
$\overline\nabla$, with $\Lambda_\tau\to\PD$ as $\tau\to0$ and
$\Lambda_\tau\to\delta_0$ (all dust) as $\tau\to\infty$, such that for the
fast-first Luce and the Mallows permutations with $n/s^2\to\tau$, where
$s^2$ is the displacement variance of Observation~\ref{obs:mallows}, the ranked
cycle lengths divided by $n$ converge in distribution in $\overline\nabla$
to $\Lambda_\tau$, and for the fast-last Luce and the reversed Mallows
permutations with $n/s^2\to\tau$ they converge to $\Lambda_{\tau/4}$. For the
fast-first Luce permutation with $\beta=\varkappa\sqrt n$, $\tau=6\varkappa^2/\pi^2$.
\end{conjecture}

Proposition~\ref{prop:twopoint} reduces the Luce second moment to
survival of a cycle minimum in both arrangements.
For fast-first Luce and non-reversed Mallows,
Corollary~\ref{cor:fast-first-survival} and Theorem~\ref{thm:mallows-window}
give the limit
\[
 h(\tau)=\frac{2\tau-1+e^{-2\tau}}{4\tau^2}
 =\tfrac12\E e^{-2\tau|U-V|},
\]
where $U,V$ are independent uniform points in $[0,1]$.
For fast labels last, exponential survival of the folded minimum at
rate $2\tau_{\rm eff}$ with $\tau_{\rm eff}=\tau/4$ would give
$h(\tau/4)$. This survival law and a two-point reduction for reversed
Mallows remain open. The second moment does not determine the ranked law.

A frozen comparison used $65\,536$ permutations in total
across $48$ cells: all four models at $\tau\in\{0.25,1,4,16\}$ and
$n\in\{8192,32\,768,131\,072\}$, with $2048$ samples per cell at $n=8192$
and $1024$ per cell at each larger size. It is descriptively consistent with $h$ at
$n=131\,072$ in all four models, while several comparisons at the smaller
sizes show visible discrepancies, and a diagnostic of the fast-first cycle
minimum still shows a residual of about $6\times10^{-4}$, some eight
standard errors, at $n=131\,072$ and $\tau=16$. The formula was found after the table of
Observation~\ref{obs:mallows} had been seen, so that table is not an
independent test of it.

\begin{remark}[Variance alone does not determine the window]\label{rem:blocks}
The conjecture is stated for the four models tested. Locality and matched
displacement variance alone are not enough for such a limit. Partition $[n]$
into consecutive blocks of width $W\asymp\sqrt n$ and take an independent
uniform permutation inside each block. A label in a full block has
displacement variance $(W^2-1)/12$, so $n/s^2$ stays bounded, but every cycle
lies in one block, so $L_1\le W=o(n)$ and there are no macroscopic cycles.
A wider universality class would need a mixing or irreducibility condition
that excludes such barriers; identifying it is a separate problem.
\end{remark}

\begin{remark}[A pattern in the table]\label{rem:half}
By~\cite[(2.1)]{Cycles}, $n\,\E\sum_j(L_j/n)^2=\E|C_U|$ for a uniform
label $U$, so with $\tau=n/s_{\rm eff}^2$ as in
Observation~\ref{obs:mallows},
\[
\tau\,\E\sum_j(L_j/n)^2=\frac{\E|C_U|}{s_{\rm eff}^2}.
\]
From the table, this quantity is about $0.107$, $0.29$, $0.37$, $0.44$,
$0.47$ and $0.49$ at $\tau=0.25$, $1$, $2$, $4$, $8$ and $16$; the
independent rerun of Figure~\ref{fig:window} gives, across the four models,
$0.105$--$0.109$, $0.28$--$0.30$, $0.37$--$0.39$, $0.43$--$0.45$,
$0.48$--$0.49$ and $0.49$--$0.51$. For fast-first Luce and non-reversed
Mallows the formula gives $\tau h(\tau)\to1/2$ when $n$ tends to
infinity at fixed $\tau$ and then $\tau\to\infty$. It leaves open the
following simultaneous limit and the shape of the distribution.

\emph{The mean.} The data suggest $\E|C_U|\sim s_{\rm eff}^2/2$ when
$n/s_{\rm eff}^2\to\infty$. For the Luce permutations this would mean
$d^2\E|C_U|\to\pi^2/12\approx0.822$ with the fast labels first and
$d^2\E|C_U|\to\pi^2/3$ with the fast labels last, as $d\to0$ with
$nd^2\to\infty$: candidates for the constants in \cite[Theorem~2.1]{Cycles}. A
direct simulation of the fast-first permutation at $nd^2=64,256,1024$ gives
$d^2\E|C_U|$ about $0.89$ at $d=0.1$, $0.85$ at $d=0.05$ and $0.835$ at
$d=0.03$ (standard errors $0.005$ to $0.03$), with no visible dependence on
$nd^2$ and decreasing towards $\pi^2/12$ as $d$ decreases. This guess is
consistent across models and values of $\tau$.

\emph{The shape.} If moreover $|C_U|/s_{\rm eff}^2$ were asymptotically
exponential with mean $1/2$, the tail rate of $d^2|C_U|$ for the fast-first
permutation would be $12/\pi^2\approx1.22$. This guess is weaker. The
empirical decay rate reported below is not constant: it rises
from about $1.0$ near $x=1$ to about $1.3$--$1.5$ by $x=4$--$6$
(Figure~\ref{fig:largest}(B)), and the moment ratios reported there fall
below their exponential values. An exponential limit law is therefore not
supported by these data.

Both guesses concern the regime above the threshold.
\end{remark}

\cite[Corollary~2.7]{Cycles} and \cite[Theorem~2.8]{Cycles} are consistent with
this: macroscopic cycles persist in the window, and no subsequential limit is
$\PD$ for any $\varkappa>0$; in the table above, the means of $\sum_j(L_j/n)^2$ are
all below the $\PD$ value $1/2$. For fast-first Luce and ordinary Mallows, the companion paper~\cite{FV} gives a proof candidate for the common limit $\Lambda_\tau$. Universality across all four models remains conjectural.

\begin{observation}[A held-out segmentation comparison]\label{obs:segmentation-test}
Consider the following candidate law on $[0,1]$: place Poisson cuts of
intensity $2\tau$, put an independent $\PD$ partition in each resulting
interval, scale its masses by the interval length, and rank all masses.
For $H_p=\sum_j(L_j/n)^p$, its predictions are
\[
 \E H_p=(p-1)\int_0^1u^{p-2}(1-u)e^{-2\tau u}\,du,
 \qquad p=2,3,4.
\]
The second-moment formula preceded this candidate and serves as a
control. For fast-first Luce and non-reversed Mallows the proof
candidates also give the limiting endpoint-pair probabilities used
below. The three-mark predictions go beyond these results. Predictions for the third and fourth moments, the
ordered-triple ratio and two spatial three-mark probabilities were frozen
before their first Monte Carlo measurement. The candidate can be read in two
ways: as a spatial law, in which the cycles of each interval occupy that
interval, or only as a law of the ranked masses. The moments $\E H_p$ depend
only on the ranked masses, whose law both readings share; the ratio below and
the three-mark probabilities depend on the labels and test only the spatial
reading.

The comparison used the four models of Observation~\ref{obs:mallows} at
matched effective times $\tau\in\{1/4,1,4,16\}$, with
$(n,M)=(8192,4096),(32768,2048),(131072,1024)$, where $M$ is the number
of independent permutations in each cell. There were $114\,688$
permutations in total. For the fast-first Luce and Mallows permutations,
the natural-label ratio
\[
 \frac{\E\sum_C\binom{|C|}{3}}
 {\E\sum_C\sum_{i<k,\ i,k\in C}(k-i-1)}
\]
was compared with $2/3$. For $(x,y,z)=(.3,.5,.7)$ and $(.2,.5,.8)$,
the probabilities that $\lfloor nx\rfloor,\lfloor ny\rfloor,
\lfloor nz\rfloor$ share a cycle were compared with
$e^{-2\tau(z-x)}/3$, and the endpoint-pair probabilities with
$e^{-2\tau(z-x)}/2$. Natural-label spatial quantities for the reversed
models were reported descriptively, without these predictions.

A scalar comparison was flagged when its deviation exceeded five Monte
Carlo standard errors. For the ratio the standard error was the larger of
the delta-method and paired-bootstrap estimates, using $1000$ resamples.
Spatial flags used inclusive equal-tailed binomial probabilities, with a
threshold of $5\cdot10^{-7}$ in either tail. A persistent miss required a
flag at every size and a largest-size absolute deviation at least half
the smallest-size deviation. None of the primary third-moment,
fourth-moment, ratio or spatial three-mark comparisons met this rule.
Seven primary comparisons and five second-moment controls were flagged,
all at $\tau=16$ and one of the two smaller sizes. No comparison was
flagged at $n=131072$, and no spatial comparison was flagged.
The largest size has the fewest permutations. At fixed per-permutation
variance, reducing the sample count from $4096$ to $1024$ doubles the
standard error; variances and deviations from the limiting predictions
also depend on $n$. At $\tau=16$ and $n=131072$ the ratio exceeded $2/3$ by about
$0.7$--$0.8\%$ in the fast-first Luce and Mallows models, at $2.5$ to $2.9$ standard errors,
and the fourth moment was below its prediction in all four models. At
$\tau=4$ and $16$ the spatial probabilities are small, and in many cells the
binomial rule could not have flagged a deficit.

These are descriptive comparisons with limiting predictions, without a
finite-size error bound or a familywise error claim. The absence of a
persistent miss is not evidence that the candidate is the limit law.
No numerical result proves or refutes a limit, and this comparison changes
neither Conjecture~\ref{conj:window} nor any proved statement.
\end{observation}

\begin{observation}[A ranked-mass comparison]\label{obs:fourmark}
A later comparison used the ranked-mass statistic
$V=\E[(H_2-h(\tau))^2]$, where $h(\tau)=(2\tau-1+e^{-2\tau})/(4\tau^2)$ is the
limit of $\E H_2$. Given the permutation, $H_2^2$ is the probability that two
independent pairs of uniform labels each share a cycle, so $V$ sees how
different cycles coexist, which the power sums $\E H_p$ do not. It depends
only on the ranked masses and so tests both readings of the candidate. Put
\[
 I_k=\int_{u,b\ge0,\ u+b\le1}24u(1-u-b)\,e^{-2\tau u-2k\tau b}\,du\,db .
\]
The candidate predicts $V=I_0/12+5I_1/24-h(\tau)^2$.

We used fast-first Luce and non-reversed Mallows permutations with
$\tau\in\{1/4,1,4,16\}$ and $n\in\{2^{13},2^{15},2^{17},2^{19}\}$,
with the predictions and the comparison rule fixed before sampling;
there were $638\,976$ independent permutations. At a given $\tau$ the rule
required a discrepancy of more than five Monte Carlo standard errors at all
four sizes, with a common sign, and a largest-size absolute deviation at least
half the smallest-size deviation. The prediction failed this comparison at
every $\tau$ for both models: the estimates lay $13.6$ to $58.6$ standard
errors below it, and at the largest size the deviation was between $0.89$
and $1.38$ times its value at the smallest.

For $\tau=1,4,16$ we also measured the covariance of the fractions of
same-cycle pairs within two windows of width $1/(64\tau)$ whose left endpoints
are $1/(4\tau)$ apart. At $n=2^{19}$ the estimates ranged from $0.0054$ to
$0.0065$; the narrow-window value under the candidate is
$e^{-1/2}/24\approx0.0253$. We report the covariance descriptively, at the
sampled width.

The comparison concerns finite sizes. The comparison alone does not decide the limiting law. For these two models the proof candidate in~\cite[Section~8]{FV} excludes Poisson segmentation even for ranked masses, by the fourth power sum.
\end{observation}

\begin{remark}[A marked-arc heuristic]\label{rem:marked-arcs}
The following heuristic, suggested by the single-arc mixing and closing steps
in the proof of Theorem~\ref{thm:mallows-window}, fits the data above.
Follow finitely many marked labels across $[0,1]$, with time $2\tau$ per unit
of distance. Each open arc of a marked cycle has a head and a tail, and each
ordered head--tail pair among the open arcs interacts at rate one: an arc
whose own head and tail meet closes, and two distinct arcs merge. After the
last mark the remaining open arcs are completed uniformly. The heuristic
gives the two-point function $e^{-2\tau(x-y)}/2$ for $0<y<x<1$, as in the proved results,
and predicts
\[
 V=\frac{I_0}{12}+\frac{4I_1}{27}+\frac{13I_4}{216}-h(\tau)^2
\]
and narrow-window covariance $e^{-2}/24\approx0.0056$. At the largest
size all eight model and time comparisons were within $1.7$ standard errors of
this value of $V$, and the covariance estimates above lie near $0.0056$. For fast-first Luce and ordinary Mallows, the companion paper~\cite{FV} gives a proof candidate for this fixed-sample rule using two-endpoint mixing for Mallows and a stopped exchange for Luce.
\end{remark}

\subsection{The largest cycle above the threshold}
\cite[Theorem~2.12]{Cycles}(a) bounds $L_1$ by $Cd^{-2}\log(nd^2)$ with
probability tending to one, and at fixed $d$, as in the table below,
\cite[Theorem~2.12]{Cycles}(b) gives a lower bound of the same order with a
constant depending on $d$. The numbers concern what the theorems leave
open: the constant, and whether the lower bound holds uniformly as $d\to0$.
For the fast-first Luce permutation at fixed $d=0.1$ and $d=0.05$, with
$nd^2=4,16,\dots,4096$ (so $n$ up to $1.6\cdot10^6$), and $24$ to $600$
samples per cell:
\begin{center}
\begin{tabular}{lcccccc}
\toprule
$nd^2$ & 4 & 16 & 64 & 256 & 1024 & 4096\\
\midrule
$\E[L_1]\,d^2$, $d=0.1$ & 1.29 & 2.13 & 2.91 & 3.77 & 4.54 & 5.42\\
$\E[L_1]\,d^2/\log(nd^2)$, $d=0.1$ & 0.93 & 0.77 & 0.70 & 0.68 & 0.66 & 0.65\\
$\E[L_1]\,d^2/\log(nd^2)$, $d=0.05$ & 0.89 & 0.74 & 0.68 & 0.66 & 0.67 & 0.62\\
\bottomrule
\end{tabular}
\end{center}
Figure~\ref{fig:largest}(A) plots the last two rows of the table against
$nd^2$, and Figure~\ref{fig:largest}(B) shows the tail of $d^2|C_U|$ from a
separate run.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{figures/largest_cycle.pdf}
\caption{Monte Carlo evidence above the threshold, fast labels first. (A) The ratio
$\E[L_1]d^2/\log(nd^2)$ from the table, at $d=0.1$ and $d=0.05$, with error
bars of two standard errors ($24$ to $600$ permutations per point).
\cite[Theorem~2.12]{Cycles} bounds $L_1$ above by order $d^{-2}\log(nd^2)$,
with a constant that is not explicit, and below by order $d^{-2}$ uniformly
and order $d^{-2}\log(nd^2)$ for $d$ bounded below. (B) The empirical
log-survival function of $d^2|C_U|$ for $U$ uniform on the middle $80\%$ of
labels, at $d=0.1,0.05$ and $nd^2=64,256,1024$ ($60$ to $400$ independent
permutations per curve; bands of two standard errors over permutations,
drawn where the lower band is positive). The dashed line has the slope
$-12/\pi^2$ that an exponential law of mean $\pi^2/12$ would give for the
fast labels first (Remark~\ref{rem:half}); it is a reference, not a
result, and the data do not support an exponential law. The
empirical decay rate is about $1.0$ near $x=1$ and steepens to about
$1.3$--$1.5$ by $x=4$--$6$.}
\label{fig:largest}
\end{figure}
For each $d$, the tail diagnostic samples $U$ uniformly from the middle
$80\%$ of labels, averages the exceedance fractions over permutations within
each cell, and then gives equal weight to the cells $nd^2=256,1024,4096$.
For this pooled empirical tail $\widehat T_d(x)$,
$-\log\widehat T_d(x)/x$ lies between $1.0$ and about $1.35$ at the tested
values $x=0.5,1,2,3,4,6,8$, increasing with $x$. \cite[Theorem~2.11]{Cycles} gives an exponential bound,
uniform over labels, $n$ and $d$, with unspecified constants; this
diagnostic is descriptive evidence about the rate, and no simultaneous
confidence statement is claimed.

A second Monte Carlo run, with the same design and the same permutations,
records the moment ratios $R_k=\E|C_U|^k/(\E|C_U|)^k$ for $U$ uniform on the
middle $80\%$ of labels; an exponential law gives $R_2=2$, $R_3=6$ and
$R_4=24$. With standard errors over permutations (delta method) in
parentheses:
\begin{center}
\small\begin{tabular}{lcccccc}
\toprule
& \multicolumn{3}{c}{$d=0.1$} & \multicolumn{3}{c}{$d=0.05$}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
$nd^2$ & 64 & 256 & 1024 & 64 & 256 & 1024\\
\midrule
$R_2$ & 1.91 (0.01) & 1.93 (0.01) & 1.92 (0.01) & 1.94 (0.01) & 1.97 (0.01) & 1.94 (0.01)\\
$R_3$ & 4.97 (0.11) & 5.12 (0.07) & 5.02 (0.05) & 5.09 (0.12) & 5.30 (0.10) & 5.13 (0.07)\\
$R_4$ & 15.9 (0.8) & 17.1 (0.5) & 16.4 (0.4) & 16.4 (0.8) & 17.8 (0.8) & 16.7 (0.5)\\
\bottomrule
\end{tabular}
\end{center}
At these values of $d$ the tail of $|C_U|$ is lighter than exponential,
consistently with the steepening decay rate. We keep the two guesses of
Remark~\ref{rem:half} apart: the limiting mean $\E|C_U|\sim s_{\rm eff}^2/2$
is consistent with all our data, while an exponential limit law is not
supported by them. Whether the ratios approach their exponential values as
$d\to0$ is open. The ratio $\E[L_1]d^2/\log(nd^2)$ in the
table is close for the two values of $d$. The fast-last arrangement was not
run for this table.

These data bear on \cite[Conjecture~11.10]{Cycles}: a lower bound $L_1\ge ad^{-2}\log(nd^2)$ with an absolute $a>0$, with high probability, whenever $nd^2\to\infty$.

\cite[Conjecture~11.10]{Cycles} concerns only the order of $L_1$. It does not
assume any particular limit law for $|C_U|$ on the scale $d^{-2}$, and in
particular not the exponential law of Remark~\ref{rem:half}.

\section{Open problems}\label{sec:open}

For the fast labels last the survival law of the folded minimum is open.
The proof candidate for Theorem~\ref{thm:tail-averaging} uses a single
part with one descending sequence of queries. The folded exposure has
additional queries, so the coupling given here does not address it.

For fast-first Luce and ordinary Mallows, the companion paper~\cite{FV}
gives a proof candidate for the ranked law. The prediction of $\Lambda_{\tau/4}$ for fast-last Luce and reversed Mallows in Conjecture~\ref{conj:window} remains open.
If Conjecture~\ref{conj:window} holds, the expected sum of squared masses
under $\Lambda_\tau$ is $h(\tau)$ for every $\tau>0$, by continuity of
the squared-mass functional and Theorem~\ref{thm:mallows-window}.

A natural candidate description is the cycle structure of a diffusive spatial
permutation on an interval with reflecting ends, in the spirit of the
one-dimensional spatial random permutations studied by Fyodorov and
Muirhead~\cite{FM} and by Drogin and Hern\'andez~\cite{DH}, whose cycles are
expected to localise on the scale $W^2$ of the squared typical displacement,
as cycles here live on the scale $d^{-2}$.

\smallskip
\noindent\textit{Temperature profiles.}
How should a fixed temperature budget be spread along the labels to
minimise the probability that two uniform labels share a cycle?
In the constant window, the exponent in the two-point formula depends
on the distance between the labels through $2\tau|x-y|$.
For a bounded nonnegative Riemann-integrable local window profile
$\tau$ on $[0,1]$, write $T(x)=\int_0^x\tau$ and fix
$\bar\tau=T(1)>0$.
Suppose the same formula holds with exponent determined by the budget
between the labels, replacing $2\tau|x-y|$ by $2|T(x)-T(y)|$.
This variable-profile extension of Hypothesis~\ref{hyp:averaging}
is unproved.

Under that assumption, averaging over the two labels would give
\[
 \E H_2\longrightarrow
 \frac12\int_0^1\int_0^1 e^{-2|T(x)-T(y)|}\dd x\dd y .
\]
View $2T(x)$ as the position of a uniform label $x$ on the budget
interval $[0,2\bar\tau]$. The double integral is then the energy of
the distribution of these positions for the kernel $e^{-|a-b|}$.
Its equilibrium measure
$(\mathrm{Leb}+\delta_0+\delta_{2\bar\tau})/(2\bar\tau+2)$
has constant potential on the interval.

The endpoint atoms explain the shape of the predicted minimiser.
Intervals on which the profile vanishes send all their labels to a
single position. To realise the two atoms, take the profile zero on
two end intervals of length $(2\bar\tau+2)^{-1}$ each and constant
in between to supply the uniform part. Under the proposed kernel
this would give $(2\bar\tau+2)^{-1}$, below the value $h(\bar\tau)$
of the constant profile. If the profile must be positive everywhere,
the predicted value is an infimum approached with small positive
end values. Simulations at $\bar\tau=1$ and $4$, with $n$ up to
$524288$, agree with this conditional prediction and with the gap
to the constant profile. They are numerical evidence only.

\appendix
\section{Proofs}\label{app:proofs}

\subsection{Proofs for Section~\ref{ss:twopoint}}\label{app:proofs2}

\begin{proof}[Proof of Lemma~\ref{lem:fewclosures}]
\emph{Fast labels first.} An open path has a tail, whose incoming edge is
missing, and a head, whose outgoing edge is missing. It can close only at the
query of the rank equal to its tail, and only by selecting its own head, which
has conditional probability at most $1/\mathcal A(t_j)\le C/w$ before the
stop. At every query of the tail there is, before the stop, a conditional
probability at least $p_0/2$ of selecting a singleton $i\le j-w$
(\cite[Lemma~10.5]{Cycles}(a), as in the proof of \cite[Lemma~10.6]{Cycles}); then the tail jumps down by at least
$\lfloor w\rfloor$, and on any other choice that does not close the path the
tail still moves strictly down. In $H$ cuts there are at most
$2+H/\lfloor w\rfloor$ such jumps, counting a final jump below the window.
Hence, as in Step~3 of the proof of \cite[Lemma~10.6]{Cycles}, the expected
number of queries of the tail before the stop is at most $C(1+H/w)$.
Multiplying by $C/w$ proves the bound. A singleton mark at its own query is
covered: selecting itself is the closing choice, and the supplied singletons
are other rows.

\emph{Fast labels last.} A closure happens at a query that is deterministic
for the marked path (a primary query at its tail or a secondary query at its
head, as in Step~4 of the proof of \cite[Lemma~10.6]{Cycles}) and selects its
other endpoint, with conditional probability at most $C/w$. We count such
queries as in Step~4, with the window of $H$ cuts in place of $N+2R$. The $H$
cuts make $H$ primary queries. Their secondary queries are made by the rows
whose deadlines lie in a set of $H$ consecutive values, and
by~\cite[(10.2)]{Cycles} and the active-count event of
\cite[Lemma~10.4]{Cycles}(2) these number at most $H+2w$; the guard in the
statement, which is observable from the initial data, makes this a
deterministic bound before the stop, and it fails only off that event. So the
window contains $O(H+w)$ queries, each an incidence with conditional
probability at most $2/w$, and the expected number of incidences is
$O(1+H/w)$. The bound of Step~4 then gives $\frac{p_0}2\E D_P\le2+O(1+H/w)$
for the number $D_P$ of queries deterministic for the marked path before the
stop. That count does not use that the selected endpoint belongs to a
different marked path, so it bounds closures as well as mergers, and
multiplying by $C/w$ proves the bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:twopoint}]
(a) Start the exposure at cut $b+R$. Outside an event of probability $o(1)$,
$b$ is then a singleton (Step~1 of the proof of \cite[Lemma~10.6]{Cycles}).
Let $\mathcal F$ be the event that the path of $a$ is closed at that cut.
Every rank above the cut has been assigned, so a cycle of $\sigma$ is closed
in the revealed graph exactly when all its vertices exceed the cut; thus
$\mathcal F=\{M_a>b+R\}$. On $\mathcal F$ the marks lie in different cycles.
On $\mathcal F^c$ the two marked paths are open and distinct; run the
stopping rule~(i)--(v) on the cuts from $b+R$ down to $b-R-N$. Mergers have
probability $O(N/w^2+1/w)+o(1)=o(1)$ (Steps~3--4 of that proof); closures of
either marked path have probability $O((N+R)/w^2+1/w)+o(1)=o(1)$ by
Lemma~\ref{lem:fewclosures}; failures have probability $o(1)$; and by
Steps~5--7 of that proof the cut $b-R-N$ is reached without another stop
with probability $o(1)$. Hence a switch occurs with probability
$\Pr(\mathcal F^c)+o(1)$, and not merely at most this. A switch is observable
when it occurs, and by \cite[Lemma~10.2]{Cycles} the marks then share a cycle with
conditional probability exactly $1/2$. On the remaining events of probability
$o(1)$ the indicator of a common cycle is at most one. Therefore
$K_n(a,b)=\frac12\Pr(M_a\le b+R)+o(1)$. Finally
$\{b<M_a\le b+R\}$ is the event that the path of $a$, open at cut $b+R$,
closes within $R$ further cuts, which has probability $O(R/w^2+1/w)+o(1)=o(1)$
by Lemma~\ref{lem:fewclosures}. This proves~\eqref{eq:twopoint-min}.

(b) Use the two-part exposure. Let $\mathcal F_j$ be the event that the path
of $a$ is closed at cut $j$. Every revealed edge ends at a vertex of
coordinate greater than $j$. On the displacement and deadline events of
\cite[Lemma~10.4]{Cycles}(3)--(4),
\begin{equation}\label{eq:folded-sandwich}
\{M^\varrho_a>j+R\}\subseteq\mathcal F_j\subseteq\{M^\varrho_a>j\}.
\end{equation}
Indeed, if all coordinates of a cycle exceed $j+R$, all its primary ranks are
above $j$ and have been revealed, and each of its secondary rows has deadline
at most $n-j$; the middle edge cannot belong to such a cycle. The second
inclusion holds because revealed edges end above the cut. As in (a), with
Lemma~\ref{lem:fewclosures} discarding closures as well as the mergers of
Step~4, a switch occurs with probability $\Pr(\mathcal F_{\varrho(b)+R}^c)+o(1)$.
By~\eqref{eq:folded-sandwich}, replacing this survival event by
$\{M^\varrho_a\le\varrho(b)\}$ changes it only on an event on which the cycle
is open just above a strip of width $O(R)$ of folded minima and closes within
$O(R)$ further cuts; by Lemma~\ref{lem:fewclosures} this has probability
$o(1)$. This proves~\eqref{eq:twopoint-min-last}.

(c) By~\cite[(2.1)]{Cycles}, $\Phi_n=n^{-2}\sum_{a,b}K_n(a,b)$. The
diagonal contributes $1/n$. The pairs excluded in (a) or (b), pairs with equal
coordinates, and the middle label number $o(n^2)$, and every term is at most
one. With the fast labels first, by symmetry of $K_n$ and~\eqref{eq:twopoint-min},
\[
\sum_{b<a}\Pr(M_a\le b)=\E(a-M_a),
\]
and the factor $2$ from ordered pairs cancels the factor $\frac12$. With the
fast labels last each coordinate below $\varrho(a)$ carries two labels, so the
corresponding sum is $2\E(\varrho(a)-M^\varrho_a)$ up to a bounded error, and
$n=2m+O(1)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:span}]
We fix the units of time for the fast-first clock estimates here and in
Appendix~\ref{app:tail-averaging}. Multiply all arrival times, including
the second times $S_i$ and the ordered first times $t_j$, by $e^{d(n-1)}$,
retaining their notation. Both exponential increments now have rate
\[
 \theta_i=e^{d(n-i)}/e^{d(n-1)}=e^{-d(i-1)} .
\]
Ranks and deadlines are unchanged. In these units $\log T_i$ has
mean $d(i-1)-\gamma$.

Let $G=\log E$ and $Z=G+\gamma$, so that $\E Z=0$ and $\E Z^2=\pi^2/6$
(Proposition~\ref{prop:displacement}); $Z$ has a bounded density and both its
tails are at most $Ce^{-|z|}$. Put $u_j=d(j-1)-\gamma$ and let $V^0_j$ be the
sum in~\eqref{eq:span} with the event
$\{\sigma(i)\le j\}=\{T_i\le t_j\}$ replaced by
$\{T_i\le e^{u_j}\}$ (and its complement replaced accordingly), a sum of
independent weighted indicators. The original rank event includes the clock
at rank $j$; equality to a deterministic reference time has probability zero. For $i=j+r$,
$r>0$, the indicator has probability $\Pr(Z\le-dr)$, and for $i=j-r$, $r\ge0$,
probability $\Pr(Z>dr)$. Riemann sums give, uniformly over the bulk cuts,
\[
d^2\E V^0_j\longrightarrow\int_0^\infty u\bigl[\Pr(Z\le-u)+\Pr(Z>u)\bigr]\dd u
=\tfrac12\E Z^2=\frac{\pi^2}{12};
\]
the parts of the sums cut off at the ends of $[n]$ vanish uniformly, since
$\eps nd\to\infty$.

\emph{Concentration.} Truncate $|i-j|$ at $R_0=\lceil K_0w\log w\rceil$ with a
fixed $K_0>10$. Each discarded indicator has probability at most
$Ce^{-d|i-j|}$, so by a union bound over $O(w^4)$ pairs none occurs, with
probability $1-o(1)$. After scaling by $d^2$ the truncated summands are at
most $Cd\log w$, with total variance at most $Cd^4\sum_{r\ge0}r^2e^{-dr}=O(d)$.
For independent centred variables bounded by $B$ with variances summing to
$v$, $\log\E e^{t\sum X_i}\le vt^2/(2(1-tB/3))$ for $0<t<3/B$, and exponential
Markov with $t=u/(v+Bu/3)$ bounds a fixed deviation $u>0$ by
$2\exp[-c/(d\log w)]$. A union over the $O(w^2)$ cuts proves the statement for
$V^0_j$.

\emph{The random rank times.} Fix $h>0$. The expected number of clocks below
$e^{u_j+v}$ is $j+v/d+O(1)+o(w)$, uniformly for $|v|\le h$ and bulk $j$ (by the
Riemann sums of the proof of Proposition~\ref{prop:displacement}), and its
variance is $O(w)$. The inequality above and a union over cuts give
$\max_j|\log t_j-u_j|\le h$ with probability tending to one. On this event
$|V_j-V^0_j|$ is at most the sum of $|i-j|$ over the labels whose log clock
lies in $[u_j-h,u_j+h]$. After scaling by $d^2$, its mean tends uniformly to
$\int_\R|u|\Pr(|Z+u|\le h)\dd u\le2h\E|Z|+h^2$, and it concentrates by the
same truncation. Letting $h\downarrow0$ after $n\to\infty$ proves the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:noclosure}]
For a history in which the path of $a$ does not close, its original
probability is its $Q$-probability times the product of the conditional
probabilities $1-q_j$ of not closing, given the same initial data. Summing
this finite identity over histories gives~\eqref{eq:likelihood}; a forced
closure contributes zero. The identity also holds for a stopped history, with
the product truncated at the stop.

For the second part, stop at the first observable failure of a count or
supply condition of \cite[Lemma~10.5]{Cycles}; these failures have original
probability $o(1)$. Forbidding the closure at a query of the tail removes none
of the singletons supplied by \cite[Lemma~10.5]{Cycles}(a): the excluded head is
above the cut or is the singleton mark itself. So under $Q$ a jump of at least
$\lfloor w\rfloor$ still has conditional probability at least $p_0/2$, and there
are at most $K_w=2+(a-b)/\lfloor w\rfloor=O(w)$ such jumps. If $J$ is the
number of queries of the tail before the stop or the end, comparison with
Bernoulli trials gives $Q(J\ge r)\le\Pr(\mathrm{Bin}(r-1,p_0/2)\le K_w)$, so
$Q(J>Bw)\le e^{-cw}$ for a large $B$ depending on $\varkappa$. Before the stop
each nonzero $q_j$ is at most $C/w$, so on $\{J\le Bw\}$ the truncated product
in~\eqref{eq:likelihood} is at least $e^{-2CB}$ for large $w$. The truncated
form of~\eqref{eq:likelihood} then gives
\[
Q(\text{an observable failure before the end})\le e^{2CB}\Pr(\text{an observable failure})+e^{-cw}=o(1).
\]
A forced closure cannot occur while the count conditions hold, so the dummy
state also has $Q$-probability $o(1)$. Before the query of rank $a$ the laws
$Q$ and $\Pr$ agree, and the failure of the conclusion of
Proposition~\ref{prop:span} on $[b,a]$ is observable with original probability
$o(1)$; adding it to the stops gives the last assertion. On the event
$\{J\le Bw\}$ we have $q_j\le C/w$, $H_{a,b}\le CB$ and
$\sum_jq_j^2\le C^2B/w$, which proves the rest.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:flux}]
We use the event $\{V_j=0\}$ and the dummy state only through the fact that
they have $Q$-probability $o(1)$ (Lemma~\ref{lem:noclosure}); any convention
for $1/V_j$ and $1/(A_j-\iota_j)$ off the regular event below may be used.

\emph{Step 1: a one-way transfer.} Complete a history of $Q$ below cut $b$ by
the original conditional rule, so that $Q$ becomes a law on the initial data
and a full permutation. Let $L=\prod_{j=b+1}^a(1-q_j)$, with $L=0$ at the
dummy state. Multiplying the finite transition probabilities, exactly as in
the proof of~\eqref{eq:likelihood}, gives
$\E_Q[\mathbf 1_FL]=\Pr(F\cap\{M_a\le b\})\le\Pr(F)$ for every event $F$. On
$\{\max_jq_j\le1/2\}$ we have $L\ge e^{-2H_{a,b}}$, and by
Lemma~\ref{lem:noclosure} $\max_jq_j\to0$ and $H_{a,b}$ is tight under $Q$, so
$\lim_{\delta\downarrow0}\limsup_nQ(L<\delta)=0$. Since
$Q(F)\le\delta^{-1}\Pr(F)+Q(L<\delta)$, it follows that
\begin{equation}\label{eq:one-way}
\Pr(F_n)\to0\quad\Longrightarrow\quad Q(F_n)\to0
\end{equation}
for every sequence of events $F_n$. This is one-way contiguity; it rests on
Lemma~\ref{lem:noclosure}, which was proved directly.

By \cite[Lemma~10.4]{Cycles}(2) and~(3), with $\nu(i)=i$, and
by~\eqref{eq:one-way}, with $Q$-probability $1-o(1)$ the following hold at
every cut $j\in[b,a]$: $\frac{19}{20}w\le A_j\le\frac{21}{20}w$; every tail of
a nonsingleton is at least $j-R/20$ (its outgoing edge goes to a rank above
$j$) and every head is at most $j+R/20$; every eligible singleton is at least
$j-R/20$. These conditions are observable at the cut. Stop before the first
query at which one fails; the stop is reached with $Q$-probability $o(1)$.
Finally let $J=\sum_{j=b+1}^a\chi_j$ be the number of queries of the tail; by
the proof of Lemma~\ref{lem:noclosure}, $Q(J>Bw)\to0$ for a large $B$.

\emph{Step 2: centring of the candidates.} We show that for each fixed
$\eps\in(0,1/2)$, under the original law,
\begin{equation}\label{eq:cand-centring}
\sup_{\eps n\le j\le(1-\eps)n}\Bigl|\frac{A_j}w-1\Bigr|\to0,
\qquad
\sup_{\eps n\le j\le(1-\eps)n}\frac{|\mathcal O_j|}{w^2}\to0
\end{equation}
in probability, and hence, by~\eqref{eq:one-way}, under $Q$ on $[b,a]$. These
statements concern the positions of the candidate rows, not the tails of their
paths. Under the original law the candidates at cut $j$ are the labels with
$T_i\le t_j<S_i$. Put $u_j=d(j-1)-\gamma$ and replace $t_j$ by $e^{u_j}$. For
$i=j+r$ the events $\{T_i\le e^{u_j}<S_i\}$ are independent, with
probability $z\,e^{-z}=\phi(\log z)$, where $z=\theta_ie^{u_j}=e^{-\gamma-dr}$
and $\phi(v)=e^ve^{-e^v}$ is the density of $G=\log E$. Riemann sums give,
uniformly over the bulk cuts,
\[
d\,\E A^0_j\to\int_\R\phi(-\gamma-u)\dd u=1,\qquad
d^2\,\E\mathcal O^0_j\to\int_\R u\,\phi(-\gamma-u)\dd u=-\gamma-\E G=0,
\]
where the superscript marks the reference time; the boundary terms vanish
uniformly since $\eps nd\to\infty$. Concentration is proved as in the proof
of Proposition~\ref{prop:span}. Truncate $|i-j|$ at $R_0=\lceil K_0w\log
w\rceil$, with $K_0$ fixed so that $cK_0>4$ for the constant $c$ of the
following bound: a discarded candidate has probability at most
$Ce^{-c\,d|i-j|}\le Cw^{-cK_0}$, and a union over the $O(w^4)$ pairs of a
label and a cut shows that none occurs, with probability $1-o(1)$. After scaling by $d^2$ the truncated summands of
$\mathcal O^0_j$ are at most $Cd\log w$ and their variances sum to at most
$Cd^4\sum_rr^2e^{-cd|r|}=O(d)$; the summands of $dA^0_j$ are at most $d$, with
variances summing to $O(d)$. The Bernstein bound in the proof of
Proposition~\ref{prop:span} and a union over the $O(w^2)$ cuts give uniform
concentration of both. To restore $t_j$, fix $h>0$; by the proof of
Proposition~\ref{prop:span}, $\max_j|\log t_j-u_j|\le h$ with probability
tending to one. On this event $|\mathcal O_j-\mathcal O^0_j|$ is at most the
sum of $|i-j|$ over the labels with $\log T_i$ or $\log S_i$ in
$[u_j-h,u_j+h]$, and $|A_j-A^0_j|$ is at most their number. Here
$\log(\theta_iT_i)=G$ and $\log(\theta_iS_i)=G_2$, the logarithm of a gamma
variable of shape two; both have finite first absolute moment and tails at
most $Ce^{-c|v|}$. After scaling, the means of these bounds tend to at most
$\sum_{Z\in\{G,G_2\}}\int_\R|u|\Pr(|Z+\gamma+u|\le h)\dd u
\le\sum_Z(2h\E|Z+\gamma|+h^2)$ and $4h$ respectively, and they concentrate by
the same truncation, since the contributions of distinct labels are
independent. Letting $h\downarrow0$ after $n\to\infty$
proves~\eqref{eq:cand-centring}.

\emph{Step 3: the tail compensator.} We show that under $Q$
\begin{equation}\label{eq:compensator}
\frac1n\sum_{j=b+1}^a\frac{\chi_j\mathcal D_j}{A_j-\iota_j}\longrightarrow x-y .
\end{equation}
Let $X_j\ge0$ be the decrease of the tail of the path of $a$ at the query of
rank $j$. The query attaches the path whose head is the selected row $i$ in
front of the path whose tail is $j$. If $\chi_j=0$ this leaves the tail of the
path of $a$ unchanged, so $X_j=0$. If $\chi_j=1$, the selected row is under $Q$
uniform among the candidates other than the head of the path of $a$, whose
term in $\mathcal D_j$ is $j-j=0$ when it is eligible; the new tail is
$i-s_j(i)$, so $X_j=j-i+s_j(i)$. Hence, given the history before the query,
\[
\E_Q[X_j\mid\mathcal F_j]=\frac{\chi_j\mathcal D_j}{A_j-\iota_j}.
\]
Before the stop of Step~1 every possible decrement is at most $R/20$. Stop
both sides at that stop, and let $M=\sum_j(X_j-\E_Q[X_j\mid\mathcal F_j])$.
Then
\[
\E_QM^2\le\sum_j\E_QX_j^2\le\frac R{20}\,\E_Q\sum_jX_j\le Rn=o(n^2),
\]
since the tail decreases and stays in $[1,n]$. At cut $a$ the tail of the
path of $a$ is $a$, because the rank $a$ is unassigned. At cut $b$ the path of
$a$ is open under $Q$ outside the dummy state and contains $a>b$, so it is not
a singleton, and before the stop its tail lies in $[b-R/20,b]$. So
$\sum_jX_j=a-b+O(R)$ with $Q$-probability $1-o(1)$, and $R=o(n)$
gives~\eqref{eq:compensator}.

\emph{Step 4: the flux.} By the last assertion of Lemma~\ref{lem:noclosure},
$d^2V_j\to\pi^2/12$ uniformly on $[b,a]$ under $Q$. The terms
of~\eqref{eq:compensator} are nonnegative, and $n/w^2=nd^2\to\varkappa^2$, so
\[
\sum_{j=b+1}^a\frac{\chi_j\mathcal D_j}{(A_j-\iota_j)V_j}
\longrightarrow\frac{12\varkappa^2}{\pi^2}(x-y)=2\tau(x-y).
\]
Write $\mathcal D_j=\mathcal W_j-\mathcal O_j$. On the regular event and
$\{J\le Bw\}$, by~\eqref{eq:cand-centring},
\[
\Bigl|\sum_{j}\frac{\chi_j\mathcal O_j}{(A_j-\iota_j)V_j}\Bigr|
\le C\,J\,\frac{\sup_{b\le j\le a}|\mathcal O_j|}{w^3}=o_Q(1),
\]
and since $0\le\mathcal W_j\le V_j$, replacing $A_j-\iota_j$ by $A_j$ in the
remaining terms changes the sum by at most $CJ/w^2=o_Q(1)$. This proves~(a).
For~(b), $H_{a,b}=\sum_j\chi_j\iota_j/A_j$, while $\sum_j1/V_j\to2\tau(x-y)$
in $Q$-probability (the display after Hypothesis~\ref{hyp:averaging}); by~(a)
it differs from $\sum_j\chi_j\mathcal W_j/(A_jV_j)$ by $o_Q(1)$. Subtracting
gives~(b), and the final assertion follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:survival-bounds}]
We use the notation of Proposition~\ref{prop:flux} and the regular event of
Step~1 of its proof.

\emph{Step 1: a rearrangement inequality.} Fix a cut $j$. A candidate
$i\le j$ is a singleton: it is a free row, so its outgoing edge is unexposed,
and its incoming edge has target rank $i\le j$, so it is unexposed as well.
Its term in $\mathcal D_j$ is $j-i$ and its term in $\mathcal W_j$ is zero. A
candidate $i>j$ is the head of an open path that is not a singleton, because
its incoming edge is revealed. The tail $t(i)$ of that path satisfies
$t(i)\le j$ and $\sigma(t(i))>j$; the term of $i$ in $\mathcal D_j$ is the
\emph{depth} $j-t(i)\ge0$ of this tail, and its term in $\mathcal W_j$ is
$(i-j)+(j-t(i))$. Distinct heads have distinct tails. Let $\mathcal E_j$ be
the number of candidates above the cut, and put
\[
\mathcal O^-_j=\sum_{i\in\mathcal C_j}(j-i)_+,\qquad
\mathcal O^+_j=\sum_{i\in\mathcal C_j}(i-j)_+ .
\]
List the depths $j-t$ of all the tails of nonsingletons at the cut, that is,
of the $t\le j$ with $\sigma(t)>j$; there are $\mathcal N_j\ge\mathcal E_j$ of
them, as many as there are heads above the cut. Let $\mathcal S_j$ be the sum
of the $\mathcal E_j$ smallest depths and $\mathcal S'_j$ the sum of the
$\mathcal E_j$ largest. The depths of the tails $t(i)$, $i\in\mathcal C_j$,
$i>j$, are $\mathcal E_j$ distinct entries of this list, so at every cut
\begin{equation}\label{eq:rearrangement}
\mathcal D_j\ge\mathcal O^-_j+\mathcal S_j\ge0,\qquad
\mathcal O^+_j+\mathcal S_j\le\mathcal W_j\le\mathcal O^+_j+\mathcal S'_j .
\end{equation}
Which heads are matched to which tails is not used.

\emph{Step 2: limits.} Under the original law, for each fixed
$\eps\in(0,1/2)$ and each fixed $u\in[0,\infty)$, uniformly over the cuts
$\eps n\le j\le(1-\eps)n$ and in probability,
\begin{gather*}
d\,\mathcal E_j\to e_1,\qquad d\,\mathcal N_j\to m_+,\qquad
d^2\mathcal O^-_j\to m_+,\qquad d^2\mathcal O^+_j\to m_+,\\
d\,\#\{t:0\le j-t\le uw,\ \sigma(t)>j\}\to F(u),\qquad
d^2\!\!\sum_{t:\,0\le j-t\le uw}\!\!(j-t)\ind{\sigma(t)>j}\to\Psi(u),
\end{gather*}
and $d^2\sum_{t\le j}(j-t)\ind{\sigma(t)>j}\to\frac12\E Z_+^2$. Indeed, at the
reference time $e^{u_j}$ of Step~2 of the proof of
Proposition~\ref{prop:flux}, the label $i=j+r$ is a candidate with
probability $\phi(-\gamma-dr)$, independently over the labels, and
\begin{gather*}
\int_0^\infty\phi(-\gamma-u)\dd u=\Pr(G<-\gamma)=e_1,\\
\int_{-\infty}^0(-u)\,\phi(-\gamma-u)\dd u=\E Z_+=m_+,\qquad
\int_0^\infty u\,\phi(-\gamma-u)\dd u=\E Z_-=m_+ .
\end{gather*}
As in the proof of Proposition~\ref{prop:span}, the
label $i=j+r$, $r>0$, is a head above the cut with probability
$\Pr(Z\le-dr)$, and the label $t=j-r$, $r\ge0$, has $\sigma(t)>j$ with
probability $\Pr(Z>dr)$; this gives the limits $m_+$, $F(u)$, $\Psi(u)$
and $\Psi(\infty)$. Each of these statistics is a sum over the labels of
independent indicators with weights at most $1$ or $|i-j|$, so the Riemann
sums, the truncation, the Bernstein bound and the restoration of the random
time $t_j$ in the proofs of Proposition~\ref{prop:span} and
of~\eqref{eq:cand-centring} apply without change. (The
identity~\eqref{eq:heads-gap} reflects that a head above the cut fails to be
a candidate exactly when its second time has also passed.)

Consequently, for every $\eta>0$, with probability tending to one, at every
bulk cut
\begin{equation}\label{eq:depth-sums}
d^2\mathcal S_j\ge\Psi(u_*)-\eta,\qquad
d^2\mathcal S'_j\le\tfrac12\E Z_+^2-\Psi(u_-)+\eta .
\end{equation}
For the first, choose $\delta\in(0,u_*)$ with
$\Psi(u_*-\delta)\ge\Psi(u_*)-\eta/2$. Since $F(u_*-\delta)<e_1$, with
probability tending to one fewer than $\mathcal E_j$ depths are at most
$(u_*-\delta)w$ at every bulk cut; then the $\mathcal E_j$ smallest depths
include all of these, whose sum is at least
$(\Psi(u_*-\delta)-\eta/2)w^2$. For the second, $\mathcal S'_j$ is the sum
of all the depths minus the sum of the $\mathcal N_j-\mathcal E_j$ smallest,
and $d(\mathcal N_j-\mathcal E_j)\to m_+-e_1=F(u_-)$; the same argument with
$u_-$ in place of $u_*$ bounds the subtracted sum from below by
$(\Psi(u_-)-\eta/2)w^2$. By~\eqref{eq:rearrangement}, with probability
tending to one, at every bulk cut
\begin{equation}\label{eq:kappa-bounds}
\mathcal D_j\ge(\kappa_--2\eta)w^2,\qquad
(\kappa_--2\eta)w^2\le\mathcal W_j\le(\kappa_++2\eta)w^2,
\end{equation}
and by~\eqref{eq:one-way} the same holds with $Q$-probability tending to one
at every cut $b\le j\le a$.

\emph{Step 3: the queries of the tail.} Fix $\eta\in(0,\kappa_-/4)$. On the
regular event $A_j-\iota_j\ge A_j-1>0$. So, with $Q$-probability tending to
one, for every $j\in[b+1,a]$, by~\eqref{eq:kappa-bounds} and
$\mathcal D_j\ge0$,
\[
\frac{\chi_j}{A_j}\le\frac{\chi_j\mathcal D_j}{(\kappa_--2\eta)w^2A_j}
\le\frac{\chi_j\mathcal D_j}{(\kappa_--2\eta)w^2(A_j-\iota_j)} .
\]
Summing over $j$, the tail compensator~\eqref{eq:compensator} and
$n/w^2\to\varkappa^2$ give
\[
\sum_{j=b+1}^a\frac{\chi_j}{A_j}\le\frac{\varkappa^2(x-y)}{\kappa_--2\eta}+o_Q(1).
\]
Since $\varkappa^2=\pi^2\tau/6$ and $\eta$ is arbitrary, this is the first
statement of~(a), and $H_{a,b}=\sum_j\chi_j\iota_j/A_j$ gives the second.
This step rests on~\eqref{eq:compensator}; it does not use the eligibility of
the head of the marked path.

\emph{Step 4: the lower bound in~\textup{(b)}.} By
Lemma~\ref{lem:noclosure}, $\sum_jq_j^2\to0$ and $\max_jq_j\to0$ in
$Q$-probability, and on $\{\max_jq_j\le1/2\}$,
$\sum_j\log(1-q_j)\ge-H_{a,b}-2\sum_jq_j^2$. By~(a), for each $\eta>0$ the
product in~\eqref{eq:likelihood} is at least $\exp(-c_{**}\tau(x-y)-3\eta)$
with $Q$-probability tending to one, and~\eqref{eq:likelihood} gives
$\liminf_n\Pr(M_a\le b)\ge\exp(-c_{**}\tau(x-y)-3\eta)$; let $\eta\downarrow0$.

\emph{Step 5: the upper bound in~\textup{(b)}.} This is the step for the fast
labels first in the proof of \cite[Theorem~2.8]{Cycles}, which is carried out
there for particular pairs of labels, applied to the pair $(a,b)$. Observe
the late squares $[k+1,n]$ of \cite[Section~6.1]{Cycles} for
$k=a-1,a-2,\dots,b$. The path of $a$ is open in the square $[k+1,n]$ exactly
when $M_a\le k$: a cycle inside $[k+1,n]$ has all its edges kept, and a cycle
closed in the square lies inside it. All these steps are in the bulk. By the
fixed-step estimates in the proof of \cite[Lemma~6.3]{Cycles}, some step is
irregular with probability $o(1)$. At a regular bulk step the open path of
$a$ closes with conditional probability at least $c_{\rm cl}/w^2$: the new
label owns its tail hole with probability at least $c/w$ by
\cite[Lemma~6.2]{Cycles}(2), and given the hole injection its head owns the
new rank with probability at least $c/w$ by \cite[Lemma~6.2]{Cycles}(1). Let
$O_k=\ind{M_a\le k}$, and let $f_k=1-c_{\rm cl}/w^2$ if the step from $k$ is
regular and $f_k=1$ otherwise. Then $O_k/\prod f$ is a nonnegative
supermartingale along $k=a-1,\dots,b$ with initial value at most one, so
\[
\Pr(M_a\le b)\le\Bigl(1-\frac{c_{\rm cl}}{w^2}\Bigr)^{a-b-1}+o(1)
\longrightarrow e^{-c_{\rm cl}\varkappa^2(x-y)} .
\]

\emph{Step 6: part~\textup{(c)}.} By~\eqref{eq:twopoint-min}, the symmetry
of $K_n$ and~(b), for $x\ne y$ in $(0,1)$,
\[
\tfrac12e^{-c_{**}\tau|x-y|}\le\liminf_nK_n(\lfloor nx\rfloor,\lfloor ny\rfloor)
\le\limsup_nK_n(\lfloor nx\rfloor,\lfloor ny\rfloor)\le\tfrac12e^{-c_{\rm cl}\varkappa^2|x-y|}.
\]
As in the proof of Theorem~\ref{thm:twopoint-conditional}, $\Phi_n$ is the
integral of $K_n(\lfloor nx\rfloor,\lfloor ny\rfloor)\in[0,1]$ over
$[1/n,1+1/n)^2$, which differs from $[0,1]^2$ by a set of measure $O(1/n)$.
Fatou's lemma and its reverse for functions bounded by one give the two
bounds on $\Phi_n$, since $\frac12\int_0^1\!\int_0^1e^{-2s|x-y|}\dd x\dd y=h(s)$.
Finally $h(s)=\int_0^1(1-u)e^{-2su}\dd u\ge\int_0^1(1-u)(1-2su)\dd u
=\frac12-\frac s3$, with $s=c_{**}\tau/2$.

\emph{Step 7: part~\textup{(d)}.} By Lemma~\ref{lem:noclosure},
$d^2V_j\to\pi^2/12$ uniformly on $[b,a]$ in $Q$-probability; divide the
bounds on $\mathcal W_j$ in~\eqref{eq:kappa-bounds} by $V_j$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:closing-mass}]
We have $N_{j-1}=\#\{a>j:M_a\le j-1\}+\ind{M_j\le j-1}$. The labels $a>j$
with $M_a=j$ are the other vertices of $C_j$ when $M_j=j$, and there are none
otherwise, so the first term is $N_j-(|C_j|-1)\ind{M_j=j}$; the second is
$1-\ind{M_j=j}$. This is the recurrence. A label $a$ is counted in $N_j$
exactly for the cuts $M_a\le j\le a-1$, which gives the sum. Also
$\sum_a\ind{M_a=j}=|C_j|\ind{M_j=j}$, so $f(j)=\E\bigl[|C_j|\ind{M_j=j}\bigr]$.

Put $g_n(u)=\E N_{\lfloor nu\rfloor}/n$ for $u\in[0,1]$, extended by zero,
and $\Delta_j=f(j)-(2\tau/n)\E N_j$. Since $0\le N_j\le n-j$, we have
$0\le g_n\le1$. Summing the recurrence in expectation from $k+1$ to $n$, with
$N_n=0$,
\[
\E N_k=(n-k)-\sum_{j>k}f(j),
\]
so $\sum_{j>k}f(j)\le n-k$ and
$n^{-1}\sum_{j>k}|\Delta_j|\le(1+2\tau)(n-k)/n$. Substituting
$f(j)=\Delta_j+(2\tau/n)\E N_j$ and taking $k=\lfloor nu\rfloor$,
\begin{equation}\label{eq:surviving-integral}
g_n(u)=(1-u)-2\tau\int_u^1g_n(v)\dd v-\rho_n(u)+O(1/n),\qquad
\rho_n(u)=\frac1n\sum_{j>\lfloor nu\rfloor}\Delta_j,
\end{equation}
uniformly in $u$, while $s(u)=(1-u)-2\tau\int_u^1s(v)\dd v$, because
$s'=2\tau s-1$ and $s(1)=0$.

\textup{(ii)}$\Rightarrow$\textup{(i)}. Fix $u\in(0,1)$ and
$\eps\in(0,1-u)$. The part of $\rho_n(u)$ over
$\lfloor nu\rfloor<j\le\lfloor n(1-\eps)\rfloor$ tends to zero by~(ii), and
the rest is at most $(1+2\tau)(\eps+1/n)$ in absolute value. So $\rho_n\to0$
pointwise on $(0,1)$, with $|\rho_n|\le1+2\tau$. The difference $e_n=g_n-s$
satisfies $|e_n(u)|\le2\tau\int_u^1|e_n(v)|\dd v+\beta_n(u)$ with
$\beta_n=|\rho_n|+O(1/n)$, and Gr\"onwall's inequality gives
$|e_n(u)|\le\beta_n(u)+2\tau\int_u^1\beta_n(v)e^{2\tau(v-u)}\dd v$, which
tends to zero by dominated convergence.

\textup{(i)}$\Rightarrow$\textup{(ii)}. By~\eqref{eq:surviving-integral},
the sum in~(ii) is
\[
\rho_n(y_1)-\rho_n(y_2)=g_n(y_2)-g_n(y_1)+(y_2-y_1)-2\tau\int_{y_1}^{y_2}g_n(v)\dd v+O(1/n),
\]
which tends to $\int_{y_1}^{y_2}(s'+1-2\tau s)=0$ by bounded convergence.

For the last assertions,
$\E N_{\lfloor ny\rfloor}/n=n^{-1}\sum_{a>\lfloor ny\rfloor}\Pr(M_a\le\lfloor ny\rfloor)$
is the integral over $v\in(y,1)$ of
$\Pr(M_{\lfloor nv\rfloor}\le\lfloor ny\rfloor)$ up to $O(1/n)$, and bounded
convergence gives $\int_y^1e^{-2\tau(v-y)}\dd v=s(y)$.
By~\eqref{eq:surviving-recurrence}, for a uniform label $U$,
$\E(U-M_U)/n=n^{-2}\sum_{j<n}\E N_j=\int_0^1g_n(v)\dd v$, which under~(i)
tends to $\int_0^1s=h(\tau)$; then~\eqref{eq:Phi-min} gives
$\Phi_n\to h(\tau)$.
\end{proof}

\subsection{Averaging at tail queries}\label{app:tail-averaging}
Use the fast-first scaling of Theorem~\ref{thm:tail-averaging},
$d=d_n$, $w=1/d$. Until the change of law at the end, $a\ge b$ may be
any deterministic bulk labels. Let $P$ denote the original law. Use the exposure with a single part of
\cite[Section~10.3]{Cycles}. All cuts considered below lie in a fixed
compact subinterval of $(0,1)$ after division by $n$.

\smallskip
\noindent\textit{Roadmap.}
Under $P$ we stop counting at closure and split the queries into
deterministic blocks.
Within a block we run two exposures from a common past.
The reference exposure fixes the times when its marked tail is queried,
while independent uniforms drive a virtual head through that exposure.
For an open start, the coupling aims to give the second path the
reference tail and the virtual head at every query in the block.
After sufficiently many queries on a regular reference exposure, the
virtual head has nearly forgotten its starting label.
Tracking how span moves between heads shows that the probability of
eligibility is then close to the eligible share of the span.
Conditioning on the reference exposure alone, we count close pairs of
observations and use this estimate for distant pairs to bound the second
moment of the reference sum.
We sum expected absolute errors over blocks, so the coupling need
only have a uniformly small failure probability per block.
A likelihood estimate transfers the stopped result to $Q_{n,a,b}$.

\subsubsection*{An array indexed by tails}

In the time units of the proof of Proposition~\ref{prop:span},
$T_i=e^{d(i-1)}Z_i^0$ with independent $Z_i^0\sim\Exp(1)$.
As in~\cite[Section~10.3]{Cycles}, $S_i$ is $T_i$ plus an independent second exponential of the same rate, with independent increments across labels. Condition on the initial data, the second times $S_i$ and ordered
first times $t_1<\cdots<t_n$. Write $B_i=\#\{r:t_r<S_i\}$ for the deadline
(called $b_i$ in~\cite{Cycles}). At cut $j$ targets above $j$ have been assigned.
The history $\mathcal F_j$ includes the initial data and those assignments.
Time runs downwards. Each $t\le j$ is the tail of exactly one open path,
including singletons. Write $F_j(t)$ for its head, the row whose outgoing
edge is missing. The array is injective and lists all free rows. Either
$F_j(t)=t$ or $F_j(t)>j$, since a nonsingleton head has an exposed incoming edge.
Put
\[
 h_j^0=F_j(j),\quad E_j=\{i:B_i\ge j\},\quad
 U_j=\{t\le j:F_j(t)\in E_j\},\quad A_j=|U_j|.
\]
All $n-j$ assigned
rows have deadlines above $j$, so $A_j=|E_j|-(n-j)$ is fixed by the initial data.

By the matching lemma for deadlines in~\cite{Cycles}, applied as in~\cite[Section~10.3]{Cycles}, the query chooses $z$ uniformly from $U_j$. Its owner is $i=F_j(z)$.
Indeed, given the second times, the first times are independently
uniform on their respective intervals $(0,S_i)$. Given also their order
statistics, all feasible matchings have equal density. Two eligible
free rows can exchange assignments to any remaining ranks, so each
is equally likely to own rank $j$.
Delete slot $j$ and, if $z<j$, set $F_{j-1}(z)=h_j^0$, leaving all other
surviving slots unchanged. Indeed the edge $i\to j$ joins the two paths,
or closes the one with tail $j$ if $z=j$. Thus an open mark at slot $u$
moves its tail only when $u=j$, in which case it moves to $z<j$ or closes.
If $u<j$ its head changes precisely when $z=u$, and then becomes $h_j^0$.
In particular $h_j^0\ge j$.

For a free row $i=F_j(t)$ put $s_j(i)=i-t$. Define the span measure
$\mu_j=\sum_{t\le j}(F_j(t)-t)\delta_{F_j(t)}$,
$V_j=\mu_j(\one)$, $\mathcal W_j=\mu_j(E_j)$,
$r_j=\mathcal W_j/V_j$ (zero if $V_j=0$), and
$\mathcal O_j=\sum_{t\in U_j}(F_j(t)-j)$, as in Proposition~\ref{prop:flux}.
For every row label, even one no longer free, define the stochastic kernel
\begin{equation}\label{eq:head-kernel}
 \mathsf K_j(i,\cdot)=\delta_i+
 \frac{\one_{E_j}(i)}{A_j}(\delta_{h_j^0}-\delta_i).
\end{equation}
This local notation is separate from the two-point function $K_n(a,b)$.
For a choice $z$ the change of measure on heads is
\[
 \mu_{j-1}-\mu_j=-s_j(i)\delta_i+(j-z)\delta_{h_j^0}.
\]
This subtracts the consumed span and adds the extra length at the other
head. It also holds for $z=j$ since the added term vanishes. Using
$j-z=s_j(i)+j-i$ gives
\begin{equation}\label{eq:head-transport}
 \mu_{j-1}=\mu_j \mathsf K_j-\frac{\mathcal O_j}{A_j}\delta_{h_j^0}
                   +\xi_j,\qquad
 \E_P(\xi_j\mid\mathcal F_j)=0.
\end{equation}
The kernels in~\eqref{eq:head-transport} are random. The noise cannot be averaged by declaring
their future values fixed.

\subsubsection*{Uniform estimates under the original law}

Fix a closed interval strictly inside $(0,1)$ containing the theorem's
$[y,x]$ in its interior. Write $J_n$ for the cuts in this interval
after division by $n$. Any fixed small enlargement still
inside $(0,1)$ may be used for clock estimates. Put
\[
 \ell=\log w,\quad R=\lceil K w\ell\rceil,\quad
 D=\lceil4w\log\ell\rceil,\quad
 m=\lceil w\ell^{20}\rceil,\quad L=\lceil w\ell^{24}\rceil .
\]
Take $K$ as in~\cite{Cycles}, enlarged if necessary. Only large $w$ matter.
In particular $D<R<m<L=o(n)$, and $n\asymp w^2$.
Constants below may depend on the fixed bulk interval and critical sequence.

\begin{lemma}[Regularity in the bulk]\label{lem:tail-regular}
With probability tending to one, simultaneously in the bulk,

\begin{enumerate}[label=\textup{(\arabic*)}]
\item $19w/20\le A_j\le21w/20$, at least $p_0 w$ eligible slots satisfy
   $t\le j-w$ and are singletons, $|B_i-i|\le R$ for all rows,
   nonsingleton endpoints and eligible singletons lie within $R$ of the cut,
   and $c w^2\le V_j\le C w^2$ for constants $0<c<C$.
\item $|\mathcal O_j|\le Cw^{7/4}$.
\item For every marked vertex, in any interval of $H$ queries its open tail
   is queried at most $C(1+H/w+\ell^2)$ times, stopping at closure.
\item In any $R$ consecutive queries at most $Cw/\ell^3$ have
   $B_{h_j^0}<j-D$.
\end{enumerate}

\end{lemma}
\begin{proof}
For the first part, \cite[Lemma~10.4(2)]{Cycles} gives the
bounds on $A_j$, and \cite[Lemma~10.5(a)]{Cycles} supplies the
eligible singletons. The deadline and displacement bounds of
\cite[Lemma~10.4(3)]{Cycles} give the $R$ bounds, since a nonsingleton
tail satisfies $\sigma(t)>j$, a nonsingleton head satisfies $\sigma(i)\le j$,
and an eligible singleton has $B_i\ge j$. Finally
Proposition~\ref{prop:span} gives $V_j/w^2\to\pi^2/12$ uniformly in probability.

For part (2) we quantify~\eqref{eq:cand-centring}. Write $u_j=d(j-1)-\gamma$,
$\gamma$ Euler's constant, $G=\log\operatorname{Exp}(1)$,
$Z=G+\gamma$, and $h=w^{-1/4}$. We use $\E Z=0$ as in Proposition~\ref{prop:displacement}. For $v=\pm h$ the count of first times below
$\exp(u_j+v)$ has mean $j+wv+O(1)$ and variance $O(w)$ uniformly.
Indeed subtract the indicator $1_{i\le j}$ from the summand in the mean.
For $s=(i-j)/w$ the resulting function is
$\Pr(Z\le v-s)-1_{s\le0}$, whose integral is $\E(v-Z)=v$
by integrating the signed difference of two half-line indicators.
Its total variation is at most two, giving $O(1)$ error in the unscaled
sum by bounding the error on each mesh cell by its oscillation. The omitted
tails are exponentially small since the scaled distance to either end
is of order $n/w$. The same exponential
tails bound the sum of Bernoulli variances by $Cw$. Bernstein's inequality
and a union bound therefore give $\max_j|\log t_j-u_j|\le h$ with probability
tending to one.

At reference time $e^{u_j}$ a row $i=j+q$ is active with probability
$\phi(-\gamma-q/w)$, $\phi(v)=e^v\exp(-e^v)$. This is the one-arrival
probability between its first and second clocks. The signed sum with
weights $q$ has mean $O(w)$ since
$\int s\phi(-\gamma-s)\,ds=-\gamma-\E G=0$ on the real line,
and the integrand has integrable derivative and exponential tails.
The same mesh estimate applies. At the actual rank time the candidates are
exactly the rows with $T_i\le t_j<S_i$. On the simultaneous rank-time event the absolute replacement error is at most the sum of $|q|$ times the indicators that either log clock lies within
$h$ of $u_j$, counting both if necessary. Its mean is $O(hw^2)$, since the
densities of the two log noises (log unit exponential and log unit-rate
shape-two gamma) are bounded by $Ce^{-c|v|}$, giving probabilities at most
$Ch e^{-c|q|/w}$. Both the reference sum and this bound use independent
rows. Their variances are $O(w^3)$ by summing $Cq^2 e^{-c|q|/w}$.
Truncate at $|q|\le C_0w\ell$ with $C_0$ large. The probability any discarded
row contributes at any cut is $o(1)$ by a union bound over $O(w^4)$ pairs,
and the discarded means are $o(1)$ by the weighted tail bound. The remaining
summands are bounded by $Cw\ell$. Bernstein at deviation $w^{7/4}$ costs
at most $2\exp(-c w^{1/2})$ per sum for large $w$. Union over cuts proves (2).

For (3), fix the mark and interval. Stop before a failed observable count
or supply test. At each open tail query, conditionally on the past, the
probability of a jump down by at least $w$ is at least a constant $p>0$
by (1). The indicated singletons are distinct from the queried path. Between
tail queries the tail stays fixed. If there are $k$ such queries, at most
$H/w$ large jumps occurred in the first $k-1$. The chance of this is at
most $\Pr(\mathrm{Bin}(k-1,p)\le H/w)$ by using a fresh uniform at each trial,
assigning the jump event an initial interval of length at least $p$ and
padding unused trials independently. Taking $k$ larger than a sufficiently
large constant times $1+H/w+\ell^2$ bounds the probability by
$\exp(-c\ell^2)$. Union over marks and intervals and removal of the stop
by (1) proves (3).

For (4), any offending head $i=h_j^0$ satisfies $j\le i\le j+R$ and
$B_i<i-D$. By \cite[Lemma~10.4(1)]{Cycles}, simultaneously at the needed bulk
ranks, this implies
\[
 e^{-d(i-1)} S_i\le e^{-d(i-1)}t_{i-D}
       \le e^{A_2-D/w}\le e^{A_2}\ell^{-4}.
\]
The event $e^{-d(i-1)}S_i\le e^{A_2}\ell^{-4}$ has probability at most $C\ell^{-8}$ by the
gamma density, and these upper bounding events are independent across rows
\emph{before} imposing any clock regularity. In any interval of at most $3R$
labels the mean count is $O(w\ell^{-7})$. Bernstein and a union over
intervals bound the counts by $w/\ell^5$ simultaneously with probability
tending to one. All possible heads over $R$ queries lie in one such interval.
Each occurrence of $h_j^0=i$ is a tail query of the path containing vertex
$i$, so (3) allows at most $C\ell^2$ occurrences per row there. This proves (4).
\end{proof}

\subsubsection*{What an independently driven head sees}

For a realized exposure, use~\eqref{eq:head-kernel} as a deterministic sequence of matrices.
A virtual head at cut $s$ starts from any $i\ge s$ and takes transitions
$\mathsf K_s,\mathsf K_{s-1},\ldots$ using independent uniforms. Its label stays at least
the current cut, since a reset at $j$ lands at $h_j^0\ge j$.

\begin{lemma}[Forgetting the starting head]\label{lem:tail-forgetting}
On the event of Lemma~\ref{lem:tail-regular}, for every bulk segment of
$m$ queries starting at $s$, the laws at $s-m$ from any two such starting
labels have total variation distance at most $\epsilon_w\to0$, uniformly.
\end{lemma}
\begin{proof}
Use the same uniform for both chains at each query. Reset each
eligible chain when the uniform is at most $1/A_j$. Once equal, they remain
equal. Divide the segment into attempts of length $R+D+\lceil w\rceil$,
discarding any remainder. During the first $R$ queries of an attempt,
the probability that either chain resets at a query with $B_{h_j^0}<j-D$
is at most $C\ell^{-3}$ by Lemma~\ref{lem:tail-regular}(4) and the count bound. If this never
happens, each chain at the end of these queries either retains its initial
label, now eligible by the $R$ bound on deadline errors, or was last reset
to a label whose deadline is at least the current cut minus $D$.
Require the next $D$ uniforms all to exceed $1/A_j$ at their respective
queries. This has probability at least
\[
 (1-20/(19w))^D\ge \ell^{-12}
\]
for large $w$, by $\log(1-u)\ge-2u$ for small $u$. Now both heads are
eligible. Until the first common reset they remain eligible, so in the
remaining $\lceil w\rceil$ queries they meet with probability at least
$1-(1-20/(21w))^{\lceil w\rceil}\ge c>0$. These successive bounds give
success probability at least $c'\ell^{-12}$ per attempt from arbitrary
entrance states. There are at least $c''\ell^{19}$ attempts. The probability
of no meeting is bounded by $\exp(-c'''\ell^7)$, which bounds the claimed
distance by coupling.
\end{proof}

\begin{lemma}[Comparison with the span measure]\label{lem:tail-span}
There are events of $P$-probability $1-o(1)$,
depending only on the exposure, and deterministic $\eta_w\to0$, on which
simultaneously for $s-k=m$ in the bulk and all $i\ge s$,
\begin{equation}\label{eq:head-test}
 \left|\delta_i \mathsf K_s\cdots \mathsf K_{k+1}\one_{E_k}-r_k\right|
 \le\eta_w .
\end{equation}
This is a statement about products along a realized exposure.
\end{lemma}
\begin{proof}
First control the noise in~\eqref{eq:head-transport} on all deadline thresholds.
Use time indices $q=0,\ldots,m-1$ for the successive queries $j=s-q$,
write $P_q=\mathsf K_{s-q}$, $e_q=\xi_{s-q}$, and $M_t=\sum_{q<t}e_q$.
With probability tending to one, for every segment and $0\le t\le m$,
\begin{equation}\label{eq:head-threshold}
 \max_{0\le v\le n}|M_t(\{i:B_i\ge v\})|\le w^{7/4}.
\end{equation}
Indeed each threshold is fixed by the initial data. Stop the differences
before the first failure of the observable endpoint and eligible singleton
bounds in Lemma~\ref{lem:tail-regular}(1). Every candidate then has $s_j(i)\le2R$ and
$j-z\le R$, so the centered threshold increment has absolute value at most
$6R$ by the exact update. Azuma's inequality bounds failure per test by
$2\exp(-c w^{7/2}/(mR^2))$. This beats every inverse power of $w$.
Union over the polynomially many tests, then use Lemma~\ref{lem:tail-regular} to remove the stop.

Next control the use of future matrices without conditioning the differences
on those matrices. Let
\[
 g_m=\one_{E_k},\qquad g_q=P_qg_{q+1}.
\]
All these functions take values in $[0,1]$ and are functions of deadline
alone. View them as functions on $\{0,\ldots,n\}$, using~\eqref{eq:head-kernel} to define them
also at missing deadline values. Write $\operatorname{var}(g)$ for the
sum of absolute successive differences on this ordered set. At a step
with cut $j$,
\begin{equation}\label{eq:head-variation}
 g_q-g_{q+1}=
 \frac{\one_{[j,n]}}{A_j}
 \big(g_{q+1}(B_{h_j^0})-g_{q+1}(\cdot)\big)
\end{equation}
in deadline coordinates. On the upper interval the update contracts
differences by $1-1/A_j$, on the lower interval it leaves them alone,
and across the boundary it adds at most $1/A_j$ to the absolute difference.
Thus $\operatorname{var}(g_q)\le 1+C m/w$.
The right side of~\eqref{eq:head-variation} itself has sup norm plus variation at most
$C(1+m/w)/w$.

If $M$ obeys~\eqref{eq:head-threshold}, then
$|M(g)|\le w^{7/4}(\|g\|_\infty+\operatorname{var}(g))$
by expanding $g$ in a constant and threshold indicators. Consequently
summation by parts in time gives the pathwise bound
\begin{equation}\label{eq:head-summation}
 \begin{split}
 \left|\sum_{q=0}^{m-1} e_q(g_{q+1})\right|
 &=\left|M_m(g_m)+\sum_{t=1}^{m-1}M_t(g_t-g_{t+1})\right|\\
 &\le C w^{7/4}\big[1+(m/w)(1+m/w)\big]=o(w^2).
 \end{split}
\end{equation}
In particular there is no martingale claim for $e_q(g_{q+1})$.
The source terms in~\eqref{eq:head-transport}, against tests of norm at most one, cost in total
at most $Cm w^{7/4}/w=o(w^2)$ by Lemma~\ref{lem:tail-regular}. Iterating~\eqref{eq:head-transport} now gives
\[
 |\mathcal W_k-\mu_s \mathsf K_s\cdots \mathsf K_{k+1}\one_{E_k}|=o(w^2).
\]
With terminal test $\one$ the same argument gives
$|V_k-V_s|=o(w^2)$ (all propagated tests are constant).
All errors are uniform deterministic bounds on the indicated events.
Since $V_s,V_k\ge c w^2$, the virtual chain starting from $\mu_s/V_s$
therefore has eligibility probability $r_k+o(1)$. This initial measure is
supported on heads above $s$, since singletons have zero span. Lemma~\ref{lem:tail-forgetting}
compares the mixture to any $i\ge s$, proving~\eqref{eq:head-test}.
\end{proof}

Call the intersection of Lemma~\ref{lem:tail-regular} and~\eqref{eq:head-threshold} over the indicated cuts the
regular event $\mathcal G$. It has probability $1-o(1)$. Its use for a
virtual chain will be conditional on an exposure independent of that
chain's driving uniforms. No transition of a genuine path is conditioned
on future regularity.

\subsubsection*{Decoupling the head coins from the observation times}

Consider a deterministic block of at most $L$ queries $s,\ldots,e+1$
inside $[b+1,a]$. Sample the genuine history up to cut $s$ before its query by $P$.
From this common history generate a reference copy (bars) by the original
rule with fresh independent randomness. Independently of the reference
randomness and initial history take uniforms $U_j^*$, one per query.
If the mark $a$ is open at $s$, start $X_s$ at its head and use~\eqref{eq:head-kernel} in the
reference copy with these uniforms, resetting if eligible and
$U_j^*\le 1/A_j$. The starting head is above $s$ for a nonsingleton, and a singleton can only be $a=s$ since $a\ge s$.
Such a singleton has its tail queried immediately, under the $u=j$ rule below.
If already closed, all marked scores are zero. For an open start the virtual
chain runs to the end even if the reference mark closes. The reference
exposure alone determines the times its own marked tail is queried.

\begin{lemma}[Coupling the two exposures]\label{lem:tail-coupling}
A genuine copy without bars, also with marginal
law $P$, can be generated so that, with probability $1-o(1)$ uniformly
over these deterministic blocks, the following hold throughout the block.

\begin{itemize}
\item If initially open, the mark stays open in both copies, has the same tail
  in both, and in the genuine copy has head $X_j$ at every pre-query cut.
\item $\sup_j |r_j-\bar r_j|=o(1)$ with a deterministic error bound.
\end{itemize}

For an initially closed mark use identical copies. The probability is
over the common past as well as the two continuations.
\end{lemma}
\begin{proof}
At each query let
$\Delta_j=\{t\le j:F_j(t)\ne\bar F_j(t)\}$. The two eligible slot sets
have the same size $A_j$. Take a bijection from $\bar U_j$ to $U_j$
fixing the intersection and pairing the remaining elements in increasing
order. Thus for the reference choice $\bar z$, its image $z_0$ is
conditionally uniform on $U_j$. If $z_0\ne\bar z$ then both belong to
$\Delta_j$. Use only the joint history \emph{before} this query to choose the
bijection. Only past choices and past uniforms, never unrevealed reference randomness, are included in this history. The fresh reference choice and the fresh uniform are independent given that history.

While the coupling is running let $u$ be the common marked tail. Generate
the genuine choice $z$ as follows.

\begin{itemize}
\item When $u=j$, or when the genuine marked head is ineligible, take $z=z_0$.
\item Otherwise $u<j$ and $u\in U_j$. If $U_j^*\le1/A_j$, set $z=u$.
  If $U_j^*>1/A_j$, keep $z_0$ unless it is $u$, in which case resample
  uniformly in $U_j\setminus\{u\}$ with additional independent randomness.
\end{itemize}

The second rule selects $u$ with probability $1/A_j$ and is uniform over
the complement on the other branch, by symmetry of the uniform default
choice there. Hence the genuine transition is correct given the joint
past. An override $z\ne z_0$ has conditional probability at most $2/A_j$.
Stop the comparison before a failed observable count or supply test in
either copy, so the complement in this rule is nonempty for large $w$.
After stopping or a declared failure, continue the genuine copy with
fresh original transitions. The reference copy and $X$ always continue
by their own rules regardless of such decisions. In particular the
uniforms for $X$ remain independent of the whole reference exposure.

Here are the failure declarations on active steps.

\begin{enumerate}
\item When $u=j$, declare failure if $z_0\ne\bar z$, if $\bar z=j$, or if
   $U_j^*\le1/A_j$. Otherwise both tails jump to the same smaller slot,
   the genuine head stays fixed, and the virtual head does too.
\item When $u<j$, declare failure if $j\in\Delta_j$ and $U_j^*\le1/A_j$.
   In the absence of failure neither marked tail moves. The genuine head
   is selected exactly at a virtual reset, since the head and virtual
   label agreed before the query. At a reset $F_j(j)=\bar F_j(j)$, so
   they agree afterwards as well.
\end{enumerate}

A genuine closure is a failure of type 1, since then $u=j$ and
$z_0=j$, forcing either a mismatch or $\bar z=j$.
This gives the desired endpoint identities inductively until failure.
The reference marked head need not agree with either of these heads. In
particular a reference transition selecting its marked head at $u<j$
does not change the common tail.

\textbf{Bounding the discrepancies.} Write $p=L/w$ and use the potential
\[
 \Psi_j=\sum_{t\in\Delta_j} (t-e+w)_+ .
\]
It starts at zero. First imagine applying the default choice $z_0$ in
the genuine array, leaving the reference choice unchanged. If the choices
differ, both affected slots were discrepant, so no new discrepancy is
created. If equal, only the common receiving slot below $j$ can acquire
a new discrepancy, and only if $j$ was discrepant. Slot $j$ is deleted.
Thus the default never increases the number or potential of discrepancies.
When $j\in\Delta_j$ and $\bar z\le j-w$, it drops the potential by at
least $w$. A transferred discrepancy lands at least $w$ lower, and
discarding it entirely removes weight at least $w$. This event on $\bar z$
has probability at least a constant $p_*>0$ before the supply stop.
Replacing the default by the genuine choice can affect at most two slots,
so adds at most two discrepancies and at most $2(L+w)$ to the default
potential.

Freeze the count and potential after the last active update, including
the update on a failure step. On active steps the preceding deterministic
comparison gives
\[
 \E[\Psi_{j-1}-\Psi_j\mid\text{joint past}]
 \le -p_* w\,\one_{\{j\in\Delta_j\}}+C(L+w)/w.
\]
By nonnegativity and summation,
\begin{equation}\label{eq:head-overrides}
 \E\sum_{\rm active}\one_{\{j\in\Delta_j\}}
       \le C p(1+p),\qquad
 \E\#\{\text{active overrides}\}\le Cp.
\end{equation}
The second bound uses the override probability. Pathwise on active steps,
$|\Delta_j|$ is at most twice the number of preceding overrides.
This is why the same discrepancy repeatedly reaching the queried position
does not invalidate the comparison.

Failures of type 2 cost at most $Cp(1+p)/w=o(1)$ by~\eqref{eq:head-overrides} and the fresh
uniform. At any active marked tail query, type 1 has conditional probability
at most $(|\Delta_j|+2)/A_j$, since only slots in the set difference
can be paired nontrivially. Sum this bound only at steps where the preceding counts of active
overrides and reference marked tail queries are below $\lceil p^2\rceil$
and $\lceil C_1p\rceil$, respectively. These restrictions are predictable.
The probability of reaching either cap is $o(1)$ by~\eqref{eq:head-overrides}, Markov's
inequality and Lemma~\ref{lem:tail-regular}(3) for sufficiently large $C_1$.
Thus type 1 costs at most $O(p(p^2+1)/w)+o(1)=o(1)$.
The observable stops have probability $o(1)$ by the original marginals.

Finally on $\mathcal G$ in both copies, each slot contributes at most
$2R$ to either span sum and agreeing slots contribute identically.
Below the override cap,
\[
 |r_j-\bar r_j|\le
 \frac{|V_j-\bar V_j|+|\mathcal W_j-\bar{\mathcal W}_j|}{c w^2}
 \le C R p^2/w^2=o(1).
\]
Both regular events and the cap hold with probability $1-o(1)$ uniformly.
This completes the coupling proof.
\end{proof}

\subsubsection*{Averaging at the selected times}

Follow the vertex $a$ through mergers. Just before query $j$ let
$\chi_j$ indicate that its path is open with tail $j$, and let
$\iota_j$ indicate eligibility of its head. Count the closing query
if it occurs and set both indicators to zero thereafter. Put
\[
 Y^a_t=\sum_{j=t+1}^{a}\frac{\chi_j}{A_j}(\iota_j-r_j),
 \qquad t\in J_n,\quad t\le a.
\]
For $\widehat Y^a$ stop the sum just before the first query with
$A_j<19w/20$ or the first that would take the number of marked
tail queries above $\lceil C_* w\rceil$. The tail is known at the
cut, so these tests precede the fresh choice. Choose $C_*$ large
enough that Lemma~\ref{lem:tail-regular}(3) precludes the count
stop on $\mathcal G$, using $n=O(w^2)$. One may stop earlier at
any observable cut.

\begin{stoppedlemma}[Error up to closure under the original law]\label{lem:tail-stopped}
Under $P$, with $\mathcal G$ as above,
\[
 \sup_{a\in J_n}\E_P\!\left[\one_{\mathcal G}\max_{t\le a}|Y^a_t|\right]
  +\sup_{a\in J_n}\E_P\max_{t\le a}|\widehat Y^a_t|=o(1),
\]
where both maxima are over $J_n$. In particular the first maximum
tends to zero in probability uniformly in the deterministic mark $a$.
\end{stoppedlemma}
\begin{proof}
Take $b=\min J_n$. Partition the queries into deterministic
blocks of length $L$ and a possible shorter last block. For each block $I$
write $Y_I$ for its sum and couple as in Lemma~\ref{lem:tail-coupling}. Each block may use a
different probability space because we will bound marginal expectations.
The reference score on that space is
\[
 Z_I=\sum_{j\in I}\frac{\bar\chi_j}{A_j}
             (\one_{E_j}(X_j)-\bar r_j),
\]
set to zero if initially closed. Here $\bar\chi_j$ refers to the genuine
marked path of the reference copy, with zero after its closure. One can
extend each marginal to a full exposure by its own original transitions,
using randomness independent of the virtual coins for the reference
completion. Thus $\bar{\mathcal G}$ can be tested using only the reference
exposure.

Condition only on the whole reference exposure, and consider
realizations in $\bar{\mathcal G}$. The virtual uniforms are
independent of this exposure. In particular the list of tail queries
can depend on the reference path's past without selecting the virtual coins. The list of
nonzero weights is now fixed, with at most $C p$ entries, each at most
$C/w$. Any interval of $m$ queries has at most $C m/w$ entries by Lemma~\ref{lem:tail-regular}(3). Put $D_j^X=\one_{E_j}(X_j)-\bar r_j$. For two observed cuts
$j>k$ with $j-k\ge m$, given also the virtual trajectory through cut
$k+m$ (before its query), the conditional mean of $D_k^X$ has absolute
value at most $\eta_w$ by~\eqref{eq:head-test}. Indeed the virtual label there is at least
$k+m$, and its next $m$ uniforms are still independent. Since $D_j^X$ is
already known and bounded by one, the conditional product mean given
the reference exposure alone has absolute value at most $\eta_w$.
Count closer pairs, including the diagonal, by $C p\,m/w$. Thus
\begin{equation}\label{eq:head-score}
 \E[Z_I^2\mid\text{reference exposure}]
 \le \frac{C}{w^2}\left(p\,m/w+\eta_w p^2\right)
 = o\big((p/w)^2\big),
\end{equation}
on $\bar{\mathcal G}$, since $m/L\to0$. No conditioning on coupling success occurs in this estimate.

On $\mathcal G$ for the genuine copy, $|Y_I|\le Cp/w$. When also the
reference is regular and the comparison succeeds with the span bound of
Lemma~\ref{lem:tail-coupling}, the two scores differ by at most $(Cp/w)o(1)$ since the times
and the head eligibility indicators match. On the remaining part of
$\mathcal G$ use the genuine bound times the $o(1)$ failure probability.
By~\eqref{eq:head-score} and Cauchy--Schwarz this proves, uniformly in $I$,
\[
 \E_P[\one_{\mathcal G}|Y_I|]
 \le \E[\one_{\bar{\mathcal G}}|Z_I|]+o(p/w)
 =o(p/w).
\]
All bounds are uniform in the deterministic $a$. The regular event
covers every vertex. The comparison uses only $a\ge s$ at the block
start and averages over the common past. On $\mathcal G$ any prefix
has at most one incomplete block, whose absolute contribution is at
most $Cp/w$ by the same query count. Hence
\[
 \E_P\!\left[\one_{\mathcal G}\max_{t\le a}|Y^a_t|\right]
 \le \sum_I \E_P[\one_{\mathcal G}|Y_I|]+Cp/w=o(1),
\]
since $(1+n/L)p/w=O(1)$ and $p/w=L/w^2=o(1)$. Stopping replaces
a prefix by a shorter one. On $\mathcal G^c$ the stopped absolute
sum is at most $20\lceil C_*w\rceil/(19w)$, and $P(\mathcal G^c)=o(1)$.
This gives the second bound. Markov's inequality gives the probability
assertion on removing $\mathcal G$.
\end{proof}

For example, at cut $s$ one can choose a representative $a\ge s$
from a fixed number of prescribed marks using the history $\mathcal F_s$.
For $t\le s$ and $|H|\le1$ the mean absolute value of
$H(\widehat Y^a_t-\widehat Y^a_s)$ is bounded by twice the sum of
the stopped expectations over those marks. This allows random
endpoints and the indicator of a starting state, without dividing
by its probability. It gives neither a bound conditional on every
history nor permission to select an arbitrary subset of queries.

\subsubsection*{Transfer to the law without closure}

Return to $a=\lfloor nx\rfloor$, $b=\lfloor ny\rfloor$ of
Theorem~\ref{thm:tail-averaging} and put $Y=Y^a_b$ without the
auxiliary count stops. Under the completed $Q_{n,a,b}$ of the proof of
Proposition~\ref{prop:flux}, reaching the dummy state requires a forced
closure, hence some $q_j=1$. Its probability is $o(1)$ by
Lemma~\ref{lem:noclosure}, since $\max_j q_j\to0$ in $Q$-probability.
Off it the path does not close on the query interval, so the very same
functional $Y$ equals the residual in Proposition~\ref{prop:flux}(b).
Apply~\eqref{eq:one-way} to $\{|Y|>\epsilon\}$ for each $\epsilon>0$.
For clarity, that transfer uses the likelihood product
$\mathcal L=\prod_{j=b+1}^a(1-q_j)$ with zero on the dummy state:
for any event $F$ on completed histories
$\E_Q[\mathcal L\one_F]=P(F\cap\{M_a\le b\})$.
Tightness of $H_{a,b}=\sum q_j$ and $\max q_j=o_Q(1)$ from
Lemma~\ref{lem:noclosure} give
$\lim_{\delta\downarrow0}\limsup_n Q(\mathcal L<\delta)=0$
by $\mathcal L\ge e^{-2H_{a,b}}$ on the nondummy event with maximum
at most $1/2$. Hence $Q(F)\le Q(\mathcal L<\delta)+P(F)/\delta$ suffices.
This transfers the stopped estimate without transferring any conditional
transition or treating $Q$ as conditioning on survival.

Now Proposition~\ref{prop:flux}(b) yields
$H_{a,b}-\sum_{j=b+1}^a1/V_j=o_Q(1)$, the assertion of
Hypothesis~\ref{hyp:averaging}.

\subsection{Proof of Theorem~\ref{thm:mallows-window}}\label{app:mallows-window}
Throughout this subsection $\delta=\delta_n>0$, $q=e^{-\delta}$,
$n\delta^2\to\varkappa^2\in(0,\infty)$ and $\tau=3\varkappa^2/\pi^2$.
Write $D_b=\max C_b$. All notation for the exposure and the walk,
including $p,r,f,G,T,H$, is local to this subsection.
The numbering for~\cite{GP} refers to the second arXiv version.

\subsubsection*{Diagonal exposure and local probabilities}

At cut $t$ reveal exactly the graph in $[t]^2$, generating $\mathcal F_t$. The components
on $[t]$ are cycles and directed open paths (arcs), including isolated vertices. Following~\cite{GP}, the first vertex of an arc is the tail, missing an incoming edge, and the last is
the head, missing an outgoing edge. There are $m_t$ of each. Use the age
$x_t(i)=\delta(t-i)$ for a vertex $i\le t$. A bulk cut is one in $[cn,(1-c)n]$
for fixed $0<c<1/2$. All limits for a deterministic bulk cut below are uniform there.

At step $t+1$ the old head feeding the new vertex and the old tail fed by it are
conditionally independent choices given $\mathcal F_t$, each allowing a null choice.
For either list in increasing label order, an endpoint of zero-based rank $j$ has probability
\begin{equation}\label{eq:mw-choices}
 d_t(j)=\frac{1-q}{1-q^{n-t}}q^j,\quad
 d_t(\varnothing)=\frac{q^{m_t}-q^{n-t}}{1-q^{n-t}}.
\end{equation}
These formulas follow from \cite[Lemma~4.1, (52)]{GP} by
subtraction for the null probabilities and by complements for their
independence. We retain the endpoints along with the arc count of
\cite[Proposition~3.3]{GP}. The one-point formula in
\cite[Lemma~3.1]{GP} is distinct from the conditional relative-order
law in \cite[Lemma~3.15]{GP}.
In the bulk $d_t(j)\le 2\delta$ for large $n$ and any rank. Thus a specified open arc
closes at the next step with probability at most $4\delta^2$. A vertex $s$ already
closed at its debut has $D_s=s$, with probability at most $2\delta$ in the bulk
by \cite[Proposition~4.2]{GP} (given earlier rows, row $s$ must take a specified remaining value).

Define, on the real line,
\[
 p(z)=(1+e^z)^{-1},\quad r(z)=1-p(z),\quad f(z)=p(z)r(z)=-p'(z).
\]
Here $f$ is the symmetric logistic density. Write $\ell(z)=\log(1+e^{-z})$.

\begin{lemma}[Crossing counts]\label{lem:mw-crossings}
In a Mallows permutation of size $N=n-O(1)$ with the same
$q$, let $B_{u,v}=\#\{i\le u:\sigma(i)>v\}$. For bulk $u$ and all $0\le v\le N$,
\begin{equation}\label{eq:mw-count}
 \delta B_{u,v}=\ell(\delta(v-u))+o_{\Pr}(1).
\end{equation}
The error tends to zero simultaneously over those $u,v$, also for the inverse permutation.
Consequently $\delta m_t=\log2+o_{\Pr}(1)$ and for either endpoint list
\begin{equation}\label{eq:mw-ranks}
 \max_i\left|\delta^{-1}d_t(j(i))-r(x_t(i))\right|=o_{\Pr}(1),\qquad
 d_t(\varnothing)=1/2+o_{\Pr}(1),
\end{equation}
simultaneously on bulk cuts, with empty maxima zero.
\end{lemma}
\begin{proof}
For the image set of the first $u$ rows, the cross inversions for a set
$\{j_1<\dots<j_u\}$ number $\sum_i(j_i-i)$. The two within-block weight sums
are the same for every such set by relabeling in increasing order. Hence its law is
that of independent Bernoulli indicators with means $p(\delta(j-u-1/2))$ conditioned
on total $u$, by the odds formula.

To bound the cost of conditioning, pair the positions equidistant
from $u+1/2$ up to distance $m-1/2$, where $m=\min(u,N-u)$.
Let $X$ count holes on the left of these pairs and $Y$ selections
on the right. The two counts are independent with the same law
$\pi_j=\Pr(X=j)$, since $1-p(-z)=p(z)$. In particular
\[
 \Var X=\sum_{i=1}^m f(\delta(i-1/2))
 \le\sum_{i\ge1}e^{-\delta(i-1/2)}
 \le C/\delta.
\]
For $I=\{j:|j-\E X|\le\sqrt{2C/\delta}\}$, Chebyshev gives
$\sum_{j\in I}\pi_j\ge1/2$. Cauchy--Schwarz gives
\[
 \Pr(X=Y)=\sum_j\pi_j^2
 \ge\frac{(\sum_{j\in I}\pi_j)^2}{\#I}
 \ge c_0\sqrt{\delta}.
\]
The unpaired positions independently take their default values
(left selected, right empty) except with probability at most
$\sum_{i>m} e^{-\delta(i-1/2)}=o(1)$, since $m$ is of bulk order.
Together these events ensure total $u$, so conditioning increases
probability bounds by at most a factor $O(\delta^{-1/2})$.

Before conditioning, any suffix sum has variance $O(\delta^{-1})$ by the same bound.
Bernstein's inequality for independent bounded variables gives probability at most
$2\exp(-c_\xi/\delta)$ of error exceeding $\xi/\delta$ from its mean for each fixed
$\xi>0$. Multiplying by the conditioning cost and summing over $O(n^2)$ pairs
still gives $o(1)$. The scaled mean is the midpoint sum for
$\int_{\delta(v-u)}^\infty p(z)\,dz=\ell(\delta(v-u))$ up to $O(\delta)$ by
monotonicity and an exponentially small omitted upper tail. Inversion preserves the
law. For a head $i$, $j(i)=\#\{k<i:\sigma(k)>t\}$. Counting the complement
among the first $i-1$ rows gives
\[
 j(i)=(i-1)-t+B^{\sigma^{-1}}_{t,i-1}.
\]
Using $\ell(-x)-x=\ell(x)$ gives $\delta j(i)=\ell(x_t(i))+o_{\Pr}(1)$
uniformly, even for old endpoints. The tails use $\sigma$ in place of $\sigma^{-1}$.
Now $e^{-\ell(x)}=r(x)$, and $m_t=B_{t,t}$. This proves~\eqref{eq:mw-ranks}.
\end{proof}

\begin{lemma}[Local edges]\label{lem:mw-edges}
Fix $k$ and $A<\infty$. For distinct rows $u_i$ and
distinct columns $v_i$ all within $A/\delta$ of a bulk cut,
\begin{equation}\label{eq:mw-density}
 \Pr(\sigma(u_i)=v_i,\ 1\le i\le k)
 =\delta^k\left(\prod_{i=1}^k f(\delta(v_i-u_i))+o(1)\right) .
\end{equation}
The error is uniform. Rows and columns may share labels.
\end{lemma}
\begin{proof}
Delete those rows and columns and compress in order. For a particular
prescribed edge let $u,v$ count remaining row and column labels strictly below its
respective coordinates. Inversions against the remaining permutation number
$B_{u,v}+(v-u+B_{u,v})$. Inversions among prescribed edges contribute at most
$\binom k2$ in total. Thus the desired probability equals $Z_{n-k,q}/Z_{n,q}$
times the expectation, under a fresh Mallows permutation of size $n-k$, of $q$
raised to the total extra inversions. The ratio is
$\prod_{h=0}^{k-1}\frac{1-q}{1-q^{n-h}}\sim\delta^k$ by the Mallows normalization
(insert successive maxima). By~\eqref{eq:mw-count} the scaled extra count per edge
is $2\ell(z)+z+o_{\Pr}(1)$ with $z=\delta(v_i-u_i)$ since compression changes
the difference by $O(k)$. The weight is bounded by one and
$\exp(-2\ell(z)-z)=f(z)$, giving~\eqref{eq:mw-density}. The same deletion gives the upper bound
$O_k(\delta^k)$ at arbitrary locations.
\end{proof}

\subsubsection*{A walk stopped at its first descent}

Let $S_0=0$ and let $S_j$ have independent successive increments of density $f$.
Set $T=\inf\{j\ge1:S_j<0\}$ and $H=-S_T$ on $T<\infty$. Use the measure
\[
 G(dy)=\sum_{j\ge0}\Pr(T>j,S_j\in dy),\qquad \rho(dy)=p(y)G(dy)
 \quad (y\ge0).
\]

\begin{lemma}[First descent]\label{lem:mw-descent}
$T$ is finite almost surely, $\rho$ is the law of $S_{T-1}$,
with atom $1/2$ at zero, and
\begin{equation}\label{eq:mw-overshoot}
 \int \rho(dy)\int_0^\infty\frac{p(y+s)}{p(y)}\,ds
 =\E H=\pi/\sqrt6.
\end{equation}
\end{lemma}
\begin{proof}
Here is the factorization argument, including the normalization. For
$0<z<1$, real $u$, set $\phi(u)=\E e^{iuS_1}$ and
$F_-(z,u)=\E[z^T e^{iuS_T};T<\infty]$. Define $F_+$ with first strict
ascent above zero. Then
\[
 1-z\phi(u)=(1-F_-(z,u))(1-F_+(z,u)).
\]
Indeed, sum $z^j\E e^{iuS_j}$ over $j\ge0$ and split each path at
its unique minimum (almost surely by continuity). Its prefix ends at a strict
record low and the suffix, measured from the minimum, stays strictly positive
after time zero. Empty pieces are allowed. Reversing the order of the suffix
increments turns this latter condition into ending at a strict record high,
preserving the sum and the product law. For fixed piece lengths the conditions
are on disjoint increments and the weights multiply. Each record generating
series is $\sum_{k\ge0}F_\pm^k$ because successive strict record increments
in time and position restart with the same law by independence after the
record time. This remains valid for defective times by counting finite records
only. The series converge absolutely. Taking reciprocals proves the identity.

At $u=0$ symmetry gives $1-F_-(z,0)=\sqrt{1-z}$, hence $T<\infty$ almost surely.
Summing over the last nonnegative position now gives
$\rho(dy)=\Pr(S_{T-1}\in dy)$ and
$\Pr(H>s)=\int G(dy)p(y+s)$ for $s\ge0$. Only $j=0$ contributes an atom at
zero. Since $p(y+s)/p(y)\le2e^{-s}$ for $y,s\ge0$, the mean is finite and the
first equality of~\eqref{eq:mw-overshoot} follows by integration. Let $z\uparrow1$ in the
factorization. Symmetry yields
$1-\phi(u)=|1-\E e^{iuH}|^2$. Divide by $u^2$ and let $u\to0$. The
two sides tend to $\operatorname{Var}(S_1)/2$ and $(\E H)^2$.
Here $\operatorname{Var}(S_1)=4\int_0^\infty x p(x)\,dx
=4\sum_{j\ge1}(-1)^{j-1}/j^2=\pi^2/3$ by the geometric expansion
(integrated terms absolutely summable) and the Basel sum. This proves~\eqref{eq:mw-overshoot}.
\end{proof}

\subsubsection*{The distribution of a replacement}

Use $\Delta_y$ for point mass. Given the exposed square set
\begin{equation}\label{eq:mw-law}
 R_t^h=d_t(\varnothing)\Delta_0+
 \sum_{P} d_t(j_{\rm tail}(P))\Delta_{x_t({\rm head}(P))+\delta},
\end{equation}
where the sum is over all open arcs. Define $R_t^l$ with head and tail exchanged.
If a specified head is chosen at the next step, the independent tail choice
would give exactly~\eqref{eq:mw-law} for the next head age of its arc, except that choosing its own tail
closes the arc. The term for that choice is deliberately left in~\eqref{eq:mw-law}.
Use the distance $d_{\rm BL}$ obtained by taking the supremum of integral
differences in absolute value over functions bounded by one with Lipschitz
constant at most one.

\begin{lemma}[Replacement at a deterministic cut]\label{lem:mw-replacement}
Uniformly over deterministic bulk cuts,
\begin{equation}\label{eq:mw-bl}
 \E[d_{\rm BL}(R_t^h,\rho)+d_{\rm BL}(R_t^l,\rho)]\longrightarrow0.
\end{equation}
\end{lemma}
\begin{proof}
It suffices by inversion to consider $R_t^h$. Fix a positive integer
$J$ and a finite $A>0$. Keep the null term and those arcs having $1\le k\le J$
vertices, ages in $[0,A]$, and both the predecessor of the tail and the successor
of the head in $(t,t+A/\delta]$. These last labels refer to the full permutation.
This truncation need not be observable at the cut. It is used only to estimate
a nonnegative submeasure of~\eqref{eq:mw-law}. Temporarily omit paths where the two exterior
labels agree.

For a test $g$ bounded by one and Lipschitz, replace the mass for each retained
path with vertices $i_1,\ldots,i_k$ by $\delta r(x_1)$ and evaluate $g$ at $x_k$,
where $x_j=x_t(i_j)$. This changes the integral by $o_{\Pr}(1)$ by~\eqref{eq:mw-ranks}, since
there are at most $1+A/\delta$ possible internal starts. A retained path is
specified by the $k+1$ edges
\[
 u\to i_1\to\cdots\to i_k\to v,\qquad u,v>t .
\]
Every realization gives a maximal open arc by uniqueness of preimages and
images. Conversely each such arc contributes exactly once. For the modified
sum the limiting mean of the $k$-vertex contribution is
\begin{equation}\label{eq:mw-arc}
 \int_{[0,A]^k} r(x_1)g(x_k)\,
 p_A(x_1)\left(\prod_{j<k} f(x_{j+1}-x_j)\right)p_A(x_k)\,d x_1\cdots d x_k.
\end{equation}
Here $p_A(x)=\int_0^A f(x+s)\,ds$. There are $k+2$ label sums, the weight contributes $\delta$, and~\eqref{eq:mw-density}
contributes $\delta^{k+1}$ times the density product, giving a Riemann sum.
The two exterior label sums give the $p_A$ factors by symmetry, including
when $k=1$ where both factors refer to the same internal vertex. Coincident
coordinates excluded from the sums are diagonals of zero volume.

For clarity, the variance of the modified sum tends to zero. Two distinct
realized arcs have disjoint internal vertices. For lengths $k,l$ and all
exterior labels distinct,~\eqref{eq:mw-density} for $k+l+2$ edges gives the product of~\eqref{eq:mw-arc}
for the two lengths in the second moment, by the same Riemann sums. The
identical-arc terms are $O_A(\delta)$ since each weight is bounded by $\delta$
and the number of arcs by $1+A/\delta$. Partial internal overlaps cannot occur.
Distinct arcs can have a common exterior label only as an exit of one and
entry of the other. Each such identification leaves at most $k+l+3$ free labels.
The $k+l+2$ edges are still distinct with rows and columns separately
distinct. By Lemma~\ref{lem:mw-edges} the resulting contribution is at most
$O_{A,J}(\delta^{-(k+l+3)}\delta^{k+l+2}\delta^2)=O_{A,J}(\delta)$.
The same argument for one path with $u=v$ gives expected modified mass
$O_{A,J}(\delta)$. No independence of arcs has been assumed.

The null term tends to $\tfrac12 g(0)$. Thus the truncated measure converges
in probability against each test to the measure given by the null atom and
\eqref{eq:mw-arc} summed over $k\le J$. This convergence holds in $d_{\rm BL}$ for fixed
$A,J$ by a finite uniform net of the unit Lipschitz tests on $[0,A+1]$
and the mass bound one for the original truncated measure. For nonnegative
tests let $A,J$ increase to infinity. Since $p_A\uparrow p$ and $rp=f$,
the limiting integral for length $k$ becomes
\[
 \int_{[0,\infty)^k} f(x_1)\prod_{j<k}f(x_{j+1}-x_j)\,p(x_k)g(x_k)\,d\mathbf x
 =\E[g(S_k);T=k+1].
\]
Together with the atom this exhausts $\rho$ by Lemma~\ref{lem:mw-descent}. In particular, by
testing with one, the omitted mass in the random measure~\eqref{eq:mw-law}, of total mass one by~\eqref{eq:mw-choices}, can be
made arbitrarily small in expectation in the limit. Explicitly, if $R^*$ and
$\rho^*$ denote the truncated random and deterministic measures, then
\[
 d_{\rm BL}(R_t^h,\rho)\le 1-R^*(1)+d_{\rm BL}(R^*,\rho^*)+1-\rho^*(1).
\]
At fixed truncations the limsup of the expected right side is
$2(1-\rho^*(1))$ by boundedness, giving~\eqref{eq:mw-bl} as the truncations grow. All estimates apply to any sequence of deterministic
bulk cuts, which gives the stated uniformity.
\end{proof}

The distinction between the cut and the marked arc matters here. Equation~\eqref{eq:mw-bl}
does not assert convergence simultaneously at random stopping times. It controls
errors in expectation at each deterministic step even when multiplied by a
history-dependent survival indicator.

\subsubsection*{Two endpoint ages and survival}

For $0<\delta<1$ define a comparison chain on $[0,\infty)$ by
\[
 P_\delta g(x)=(1-\delta r(x))g(x+\delta)+\delta r(x)\rho(g).
\]
Write $B_\delta=P_\delta\otimes P_\delta$ for the independent pair transition,
and $F(x,y)=r(x)r(y)$.

\begin{lemma}[Mixing and the closing constant]\label{lem:mw-mixing}
With $H_\delta=\lfloor L/\delta\rfloor$ for
fixed $L>0$,
\begin{equation}\label{eq:mw-mix}
 \limsup_{\delta\downarrow0}
 \|B_\delta^{H_\delta}F-6/\pi^2\|_\infty\le 2e^{-L/2}.
\end{equation}
\end{lemma}
\begin{proof}
Starting at a draw $y$ from $\rho$, the probability of no replacement
for $k$ steps is $s_k(y)=\prod_{j=0}^{k-1}(1-\delta r(y+j\delta))$. Put
$Z_\delta=\int\rho(dy)\sum_{k\ge0}s_k(y)$. The probability
\[
 \nu_\delta(g)=Z_\delta^{-1}\int\rho(dy)\sum_{k\ge0}s_k(y)g(y+k\delta)
\]
is invariant. Indeed the shift term gives all $k\ge1$ and
$\sum_k s_k(y)\delta r(y+k\delta)=1$ supplies $k=0$, since
$s_k\le(1-\delta/2)^k$. Thus $\nu_\delta(r)=1/(\delta Z_\delta)$.
For fixed $y,s$,
\[
 s_{\lfloor s/\delta\rfloor}(y)\longrightarrow
 e^{-\int_0^s r(y+v)\,dv}=p(y+s)/p(y)
\]
by expanding the logarithm with error $O(s\delta)$ and using $p'/p=-r$.
Integrating in $s$ and $y$ with the bound $e^{1/2-s/2}$ gives
$\delta Z_\delta\to\pi/\sqrt6$ by~\eqref{eq:mw-overshoot}. The kernel dominates
$(\delta/2)\rho$ at every state. Couple two copies by using this common
draw with probability $\delta/2$ at each step and running together after
meeting. The difference of $P_\delta^k r$ from $\nu_\delta(r)$ is uniformly
at most $(1-\delta/2)^k$. Taking products gives~\eqref{eq:mw-mix}.
\end{proof}

\begin{lemma}[Survival]\label{lem:mw-survival}
Uniformly for bulk indices $b\le t$ in a common
fixed bulk interval,
\begin{equation}\label{eq:mw-survive}
 S_b(t):=\Pr(D_b>t)=\exp[-(6/\pi^2)\delta^2(t-b)]+o(1).
\end{equation}
\end{lemma}
\begin{proof}
Put $I_t=\one_{\{D_b>t\}}$. This is the observable indicator
that the arc of $b$ is open, since a closed component in the square is
already an entire cycle and conversely any entire cycle below the cut is visible. Denote its
head and tail ages by $X_t,Y_t$, assigning arbitrary values on closure. Write
$\mu_t(g)=\E[I_tg(X_t,Y_t)]$ for its subprobability law. In this proof
$\mu_t$ depends on $b$. Given the history on survival, let $\alpha,\beta$
be the probabilities~\eqref{eq:mw-choices} of picking that head and that tail, with both
set to zero after closure. The exact loss is
\begin{equation}\label{eq:mw-loss}
 S_b(t)-S_b(t+1)=\E[I_t\alpha\beta]
 =\delta^2\{\mu_t(F)+o(1)\}.
\end{equation}
Indeed the choices are conditionally independent and~\eqref{eq:mw-ranks} controls both errors
in mean by boundedness. This estimate is uniform in $b,t$ since~\eqref{eq:mw-ranks} covers
the full lists.

For tests $g$ bounded by one, Lipschitz with constant at most $C$ in the sum
distance, for any fixed $C$ the one-step comparison is
\begin{equation}\label{eq:mw-step}
 \sup_{b,t,g}\big|\mu_{t+1}(g)-\mu_t(B_\delta g)\big|=o_C(\delta) .
\end{equation}
To see this, abbreviate $x'=X_t+\delta$, $y'=Y_t+\delta$. On survival the
conditional expectation for the next step, including its survival indicator,
differs by at most $2\alpha\beta$ from
\[
 (1-\alpha)(1-\beta)g(x',y')
 +\alpha\int g(z,y')R_t^h(dz)+\beta\int g(x',z)R_t^l(dz).
\]
The first term counts no marked selection. A selected head alone extends to
the new vertex or joins the arc at the independently selected tail, retaining
the old marked tail. The tail case is the inverse. The two integrals each
included a spurious term for simultaneous marked selection, when the true
contribution is zero. Replacing the two measures by $\rho$ costs in expectation
at most $2\delta\max(1,C)$ times the left side of~\eqref{eq:mw-bl}. Replacing $\alpha,\beta$
by $\delta r(X_t),\delta r(Y_t)$ costs $o(\delta)$ by~\eqref{eq:mw-ranks}. Restoring the product
kernel's single and double replacement probabilities costs $O(\delta^2)$.
These are estimates under the original law multiplied by $I_t\le1$. In
particular no conditioning on a rare trajectory or on future survival is used.

For $j\le H_\delta$, $B_\delta^j F$ is the product of two copies of
$P_\delta^j r$. These functions are bounded by one with Lipschitz constants
bounded in terms of $L$ alone, since
$\operatorname{Lip}(P_\delta g)\le\operatorname{Lip}(g)+2\delta\operatorname{Lip}(r)$
when $\|g\|_\infty\le1$. For $t-b\ge H_\delta$, telescope~\eqref{eq:mw-step} over the last
$H_\delta$ steps, with the corresponding remaining powers as tests. In detail, for
$H=H_\delta$ the difference
$\mu_t(F)-\mu_{t-H}(B_\delta^H F)$ is
\[
 \sum_{j=0}^{H-1}\left[\mu_{t-j}(B_\delta^jF)
 -\mu_{t-j-1}(B_\delta^{j+1}F)\right].
\]
Each term is $o_L(\delta)$ by~\eqref{eq:mw-step}, so
\[
 \mu_t(F)=\mu_{t-H_\delta}(B_\delta^{H_\delta}F)+o_L(1).
\]
In the same time the total survival loss is at most $4H_\delta\delta^2$.
Thus for $\lambda=6/\pi^2$,
\[
 \limsup_n\sup_{t-b\ge H_\delta}|\mu_t(F)-\lambda S_b(t)|
 \le 2e^{-L/2}
\]
within the bulk interval. For the first $H_\delta$ steps use the bound
$1+\lambda$ instead. Applying~\eqref{eq:mw-loss} gives the recursion
$S_b(t+1)=(1-\lambda\delta^2)S_b(t)+\delta^2 e_{b,t}$,
where the sum of $\delta^2|e_{b,t}|$ over all steps from any bulk $b$ to the
upper bulk endpoint has limsup at most $2\varkappa^2 e^{-L/2}$, uniformly in $b$.
Let $L\to\infty$. Since $S_b(b)=1-O(\delta)$ and the recursion multiplier
is in $[0,1]$ for large $n$, the difference from $(1-\lambda\delta^2)^{t-b}$
is uniformly $o(1)$. Finally $n\delta^4\to0$ proves~\eqref{eq:mw-survive}.
\end{proof}

Taking $t=a-1$ gives the first survival estimate in Theorem~\ref{thm:mallows-window} because
$\lambda n\delta^2\to2\tau$. Conjugating by label reversal preserves every
inversion count and gives the second, using a slightly enlarged bulk interval and the exact identity
$\Pr(M_a\le b)=\Pr(D_{n+1-a}\ge n+1-b)$.

\subsubsection*{Two labels and exchange of outgoing edges}

The following argument only needs~\eqref{eq:mw-choices}, the debut bound and bulk control of
$m_t$. It gives the reduction independently of the walk computation.

At any cut, swapping the images of two open heads preserves the revealed
square. If their ranks differ by $d$, the inversion count changes by at most
$2d-1$. Indeed only their mutual comparison and comparisons with intervening
positions can affect the total, and an intervening row with image at most $t$
contributes the same combined count. All other intervening rows are open heads.
Thus conditional on the square, the probabilities of paired completions have
ratio in $[e^{-2\delta d},e^{2\delta d}]$. For heads of distinct open arcs this
involution toggles whether those arcs belong to one final cycle. Cutting the
two outgoing edges and exchanging their destinations joins different cycles
or splits a common cycle, separating the two heads. The marked labels in
the arcs remain connected to their respective heads.

\begin{lemma}[Exchange of two heads]\label{lem:mw-exchange}
Uniformly for the pairs in Theorem~\ref{thm:mallows-window},
$K_n(a,b)=\frac12\Pr(D_b\ge a)+o(1)$, and also
$K_n(a,b)=\frac12\Pr(M_a\le b)+o(1)$.
\end{lemma}
\begin{proof}
At cut $a-1$ the mark $b$ is open exactly on $D_b\ge a$.
Otherwise the labels cannot meet. Given an open mark, step $a$ touches
either end of that mark with probability at most $4\delta$. The unconditional
probability of $D_a=a$ is at most $2\delta$ by \cite[Proposition~4.2]{GP}, including both a fixed
point and closure through any old arc. On $D_b\ge a$ off these exceptions
the two labels are on distinct open arcs at cut $a$. Call that distinct-open event $B$, so $\Pr(B)=\Pr(D_b\ge a)+O(\delta)$
and the common-cycle contribution outside $B$ is $O(\delta)$.

Fix $0<\gamma<1$. While both arcs are open and distinct, seek a cut at
which their heads differ in label by at most $\gamma/\delta$. Use up to
$J$ consecutive blocks of $m=\lfloor\gamma/\delta\rfloor$ steps after $a$,
where $J$ is fixed before taking $n\to\infty$. All these cuts are in a
slightly enlarged bulk interval. At any step while distinct and open the
probability of a closure of either arc or their merger is at most
$16\delta^2$, since a marked head and a marked tail must both be chosen.
Thus the chance of any such interruption is $o(1)$ over these blocks.

At a block start with $\delta m_t\le2$, throughout the block the scaled
arc count is at most $3$ since each step increases it by at most one.
By~\eqref{eq:mw-choices} each specified head then has probability at least $c_1\delta$
and the null tail probability is at least $c_1$ for some absolute $c_1>0$
and large $n$. Prescribe one step in the first half choosing the first
marked head with null tail, and one in the second half choosing the other
marked head with null tail. At every remaining step require no marked
endpoint chosen, of conditional probability at least $1-8\delta$.
These prescriptions preserve the distinct open arcs and leave both heads
born in this block. They are disjoint across the choices of the two steps.
By multiplying the conditional bounds, their union has probability at least
\[
 \lfloor m/2\rfloor^2 c_1^4\delta^2(1-8\delta)^{m-2}\ \ge c_\gamma>0
\]
for large $n$. The event can be evaluated by running the actual exposure
through the block even if closeness occurs earlier. The probability of a
bad start among the $J$ deterministic blocks is $o(1)$ by~\eqref{eq:mw-ranks}.
Iterated conditioning at block starts therefore bounds the probability of
$B$ with no successful cut by $(1-c_\gamma)^J+o(1)$, including interruptions.

At the first such cut the event of stopping and the marked heads are measurable
from the square, as all earlier squares are its restrictions. Their rank
difference is at most the label difference, so the conditional probability
of a common cycle lies between $1/(1+e^{2\gamma})$ and
$e^{2\gamma}/(1+e^{2\gamma})$ by the involution. First send $n\to\infty$,
then $J\to\infty$, then $\gamma\downarrow0$. This gives the first reduction
uniformly, with no lower bound on $a-b$ beyond positivity. Apply it to the
reflected pair $n+1-b>n+1-a$ for the second.
\end{proof}

\begin{proof}[Proof of the moment formula in Theorem~\ref{thm:mallows-window}]
The exact relation for two independent uniform
labels is $\Phi_n=n^{-1}+2n^{-2}\sum_{a>b}K_n(a,b)$. Pairs lost by the bulk
restriction contribute $O(\eps+1/n)$ after normalization. Since
$\sum_{b<a}\Pr(M_a\le b)=\E(a-M_a)$, Lemma~\ref{lem:mw-exchange} and then
$\eps\downarrow0$ give the minimum representation in Theorem~\ref{thm:mallows-window}. Using the survival estimates
in the same sum gives the Riemann integral
\[
 \int_0^1\int_0^x e^{-2\tau(x-y)}\,dy\,dx
 =\int_0^1(1-u)e^{-2\tau u}\,du=h(\tau)
\]
by elementary integration. It is strictly less than $\int_0^1(1-u)\,du=1/2$.
\end{proof}

\subsubsection*{Weighted exchanges and dust}

\begin{proof}[Proof of Lemma~\ref{lem:mw-weight}]
The result is immediate for $W\le2s$. Otherwise sum $w_iw_j$ over
ordered pairs with $i$ in a cycle of weight at most $s$ and $j$ outside that
cycle. The sum is at least $(W-s)$ times the mass in small cycles. For each
fixed pair exchange the \emph{incoming} edges at $i,j$, equivalently the destinations
of their two predecessors, at cost at most $B$ in probability ratio. The
map is an involution for fixed $i,j$. In the joined cycle the interval from
$i$ inclusive forward up to $j$ exclusive has exactly the old weight of
the cycle of $i$. For each resulting permutation and fixed $j$ the eligible
$i$ have total weight at most $s$, by walking backwards from the predecessor
of $j$ until the cumulative weight would exceed $s$, stopping before $j$.
Thus the expected pair sum is at most $BsW$. Divide by $W-s>W/2$.
\end{proof}

\begin{proof}[Proof of the remaining assertions of Theorem~\ref{thm:mallows-window}]
At a fixed cut, contract each open arc to an index.
Following the outgoing edge of its head through vertices above the cut until
the next old tail gives a permutation of the indices, by tracing cycles.
From any completion all destination exchanges
are possible by swapping images of old heads, and these exchanges generate
all permutations of the trace. The same swaps biject the completion fibers.
The outgoing exchange bound preceding Lemma~\ref{lem:mw-exchange} therefore gives the conditional trace law
the ratio bound $B=\exp(2\delta m_t)$, irrespective of the lengths of the arcs.
With $w_i$ the number of vertices in arc $i$, each trace cycle has weight
at most the size of its full cycle. Consequently, on $\delta m_t\le2$, the
conditional expected number of labels in open arcs whose final cycle has
size at most $\eta n$ is at most $2e^4\eta n$ by Lemma~\ref{lem:mw-weight}. The empty trace
also satisfies this bound.

Fix $0<\eps<1/2$ and divide the integer bulk interval
$[\eps n,(1-\eps)n]$ into $J$ consecutive pieces of sizes at most
$n/J+1$. For each piece use the cut $t$ at its right end. A label $b$ in
that piece is closed by then with probability at most
$2\delta+4(t-b)\delta^2$ by~\eqref{eq:mw-choices} and \cite[Proposition~4.2]{GP}. Otherwise its contribution to the small-cycle
count is included in the open-arc estimate at $t$. Pay at most $n$ labels
on a bad cut, of probability $o(1)$ for fixed $J$ by~\eqref{eq:mw-ranks}. Dividing by $n$,
summing the bounds and taking limsup gives
\[
 \limsup_n\E\left[n^{-1}\sum_C |C|\one_{\{|C|\le\eta n\}}\right]
 \le 2\eps+4\varkappa^2/J+2e^4 J\eta .
\]
Take $\eta\downarrow0$, then $J\to\infty$, then $\eps\downarrow0$.

For ranked lengths, the mass beyond $\lceil1/\eta\rceil$ is bounded by that
small-cycle fraction. The finite initial sums are continuous in the coordinate
topology, so in any subsequential limit their expectations increase to one.
The sum is bounded by one, hence equals one almost surely. Moreover
$\sum_j x_j^2$ is continuous on the ranked subprobability simplex since the
tail beyond $k$ is at most $1/(k+1)$. Under $\mathrm{PD}(1)$ its expectation
is $1/2$. Indeed in the size-biased $\GEM$ stick-breaking order the
expected square of piece $j$ is $(1/3)^j$ by independence. Ranking
does not change the sum of squares. Thus $h(\tau)<1/2$ excludes
$\PD$ for every subsequential limit.
\end{proof}

\subsection{Proofs for Section~\ref{sec:numerics}}\label{app:proofs3}

\begin{proof}[Proof of Proposition~\ref{prop:displacement}]
(a) Condition on $G_i=g$. Label $j$ finishes before label $i$ exactly when
$d(j-1)+G_j<d(i-1)+g$, and $\sigma(i)=1+\#\{j:T_j<T_i\}$, so
\[
D_i=\sum_{h=1}^{n-i}\ind{G_{i+h}<g-dh}-\sum_{h=1}^{i-1}\ind{G_{i-h}>g+dh}.
\]
Given $G_i=g$ these indicators are independent. Write
$F_G(u)=\Pr(G\le u)=1-\exp(-e^u)$ and $m_i(g)=\E(D_i\mid G_i=g)$, so that
\[
m_i(g)=\sum_{h=1}^{n-i}F_G(g-dh)-\sum_{h=1}^{i-1}\bigl(1-F_G(g+dh)\bigr).
\]
The conditional variance of an indicator is at most its conditional mean,
and $\Pr(G_{i+h}<G_i-dh)=\Pr(G_{i-h}>G_i+dh)=1/(1+e^{dh})$, by the
computation in the proof of \cite[Proposition~11.4]{Cycles}(a). Hence
\[
\E\Var(D_i\mid G_i)\le2\sum_{h\ge1}\frac1{1+e^{dh}}\le\frac2{e^d-1}\le\frac2d,
\]
and $\|d(D_i-m_i(G_i))\|_2\le\sqrt{2d}$.

The functions $t\mapsto F_G(g-t)$ and $t\mapsto1-F_G(g+t)$ are decreasing on
$[0,\infty)$ with values in $[0,1]$. For such a function $f$ and $N\ge0$ the
right Riemann sum satisfies
$0\le\int_0^{dN}f(t)\dd t-d\sum_{h=1}^Nf(dh)\le d$. Applying this to both
sums, $dm_i(g)$ differs by at most $2d$ from
\[
\int_0^{d(n-i)}F_G(g-t)\dd t-\int_0^{d(i-1)}\bigl(1-F_G(g+t)\bigr)\dd t .
\]
With $G'$ an independent copy of $G$, the integrals over $[0,\infty)$ are
finite and
\[
\int_0^\infty F_G(g-t)\dd t-\int_0^\infty\bigl(1-F_G(g+t)\bigr)\dd t
=\E(g-G')_+-\E(G'-g)_+=g-\E G'=g+\gamma .
\]
It remains to bound the two omitted tails in $L^2$. For $t\ge0$,
$\E F_G(G_i-t)=\Pr(G'\le G_i-t)=1/(1+e^t)$ and
$\E\bigl(1-F_G(G_i+t)\bigr)=\Pr(G'>G_i+t)=1/(1+e^t)$; as both variables lie
in $[0,1]$, their $L^2$ norms are at most $e^{-t/2}$. By Minkowski's integral
inequality, for $B\ge0$,
\[
\Bigl\|\int_B^\infty F_G(G_i-t)\dd t\Bigr\|_2\le2e^{-B/2},\qquad
\Bigl\|\int_B^\infty\bigl(1-F_G(G_i+t)\bigr)\dd t\Bigr\|_2\le2e^{-B/2}.
\]
Taking $B=d(n-i)$ and $B=d(i-1)$ and combining the four estimates by the
triangle inequality gives~\eqref{eq:displacement-L2}.

(b) By hypothesis $d_n(i_n-1)\to\infty$ and $d_n(n-i_n)\to\infty$, and
$d_n\to0$, so the right-hand side
of~\eqref{eq:displacement-L2} tends to zero. Since $G_{i_n}+\gamma$ has the
law of $G+\gamma$ for every $n$, convergence in $L^2$ gives the convergence
in distribution. It also gives convergence of the first two moments: with
$X_n=d_nD_{i_n}$ and $Y_n=G_{i_n}+\gamma$, $|\E X_n-\E Y_n|\le\|X_n-Y_n\|_2$
and $|\E X_n^2-\E Y_n^2|\le\|X_n-Y_n\|_2(\|X_n\|_2+\|Y_n\|_2)$, and
$\|Y_n\|_2$ does not depend on $n$. Hence $d_n^2\Var(D_{i_n})\to\Var G$.
Finally $\E e^{tG}=\E E^t=\Gamma(1+t)$ for $t>-1$, and
$\log\Gamma(1+t)=-\gamma t+\frac12\zeta(2)t^2+O(t^3)$ near $t=0$, so
$\E G=-\gamma$ and $\Var G=\zeta(2)=\pi^2/6$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:empirical-variance}]
Put $X_i=dD_i$ and $Y_i=G_i+\gamma$, and let $\eps_i$ be the right-hand side
of~\eqref{eq:displacement-L2}. For $d\le1$, $\eps_i\le\sqrt2+2+4$, and
$\|Y_i\|_2=\pi/\sqrt6$, so $\|X_i\|_2+\|Y_i\|_2\le C_0$ for an absolute
$C_0$. By the Cauchy--Schwarz inequality,
$\E|X_i^2-Y_i^2|\le\|X_i-Y_i\|_2\,\|X_i+Y_i\|_2\le C_0\eps_i$. Averaging,
\[
\frac1n\sum_{i=1}^n\eps_i\le\sqrt{2d}+2d+\frac4n\sum_{k\ge0}e^{-dk/2}
=\sqrt{2d}+2d+\frac4{n(1-e^{-d/2})}\le C\Bigl(\sqrt d+\frac1{nd}\Bigr),
\]
using $1-e^{-d/2}\ge d/4$ for $d\le1$. The $Y_i^2$ are independent with
mean $\E(G+\gamma)^2=\Var G=\pi^2/6$ and finite variance, so
$\E\bigl|\frac1n\sum_iY_i^2-\frac{\pi^2}6\bigr|\le(\Var(Y_1^2)/n)^{1/2}$.
The triangle inequality combines the two bounds.
\end{proof}

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses
(OpenAI Codex and Anthropic Claude Code). Both systems reviewed earlier
arguments. The present clarification of the time units and the stopped
estimate used OpenAI Codex. The author designed and directed the research
program. \par
Ten of the numbered statements of Sections~\ref{ss:twopoint} and~\ref{sec:numerics} are stated in
Lean~4, and Theorem~\ref{thm:twopoint-conditional} is derived there from the Lean statements of the
results it cites; these Lean statements are not yet in a public release of the library
positive-geometry-lean. Proposition~\ref{prop:survival-bounds} and Lemma~\ref{lem:closing-mass} are not
stated in Lean. Lemma~\ref{lem:tail-stopped} and the proof candidates for Theorems~\ref{thm:tail-averaging} and~\ref{thm:mallows-window}
and Corollaries~\ref{cor:fast-first-survival} and~\ref{cor:closing-mass}
are on paper only.
The numerical observations are Monte Carlo estimates and enter no proof. \par
The decision to circulate this paper, and the judgment that the process behind it makes the results
worth a referee's time, are the author's; the mathematics itself awaits external verification. The
results are offered as proof candidates pending external review, and no claim in this paper should
be treated as established until that review has occurred.

\end{document}